\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Adding variables to smooth quartics},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Adding variables to smooth quartics}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a polynomial construction that adds a variable to a smooth
affine equation of degree at most four and preserves its integral
points over every subring of the totally real algebraic integers.
A real inequality forces the new coordinate onto a graph by the
norm, and elimination bounds the parameters at which the quartic
can be singular.
Iteration gives, over a single computable full ring of integers in
an infinite totally real multiquadratic field, smooth quartics in
each fixed number of variables from three onwards.
Their solution sets have one nonempty finite part for each distinct
output of a program, with polynomial dependence on the program and
the input.
Every equation in this family has infinitely many rational points
integral and smooth simultaneously at any prescribed finite set of primes.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

For a computable algebraic extension one can ask how many
variables separate a root test from an undecidable existence
problem. We construct a ring of integers for which one variable
is decidable and two suffice for a complete problem, even on
a family of affine plane quartics smooth at every finite point.
Each input is given by a single polynomial rule.
We also require simultaneous local points on the same
equation. Our main example is a quartic surface. We also
give a rational surface in degree five.
In higher dimension we change the quadratic coefficient of
the last variable, which keeps the degree at six regardless
of the number of added variables.
Corollary~\ref{cor:high137} also gives quartics in every
higher arity if one needs only existence. In that construction
each nonempty integral fibre is infinite. A linear change
of variables and a restriction of the coefficient fields
of the unknowns restore finite fibres in four variables.

Sun and Xie~\cite[Theorem 1.1]{SX} give representations with
four natural numbers or five ordinary integers. Shlapentokh
\cite{Sh103} studied definability and undecidability in
extensions of totally real fields. Ganz~\cite[Theorem 5.2(3)]{Ganz103}
gives a computable algebraic field with a decidable root
set and a complete decision problem for systems of quadratics
in three variables. Our construction concerns the ring of
integers of an infinite field and its indicated enlargements.
It leaves open the unrestricted three- and four-variable
problems over \(\Z\).

\subsection{Preserving the individual solutions}
We now obtain the same finite groups in every arity at least
three over one and the same full ring. For the passage from
three variables to four no change of field is needed.
The construction below, proved in Section~\ref{sec:tower139},
applies independently of the program encoding.

\begin{restated}{th:tower139}
Fix \(n\ge1\). For each nonzero \(f\in\Z[x_1,\ldots,x_n]\)
of degree at most four with smooth affine zero locus over
\(\Q\), put
\[
\begin{aligned}
 A&=1+\sum_{\alpha} f_\alpha^2,\qquad M=8A,\qquad
 S=1+\sum_{i=1}^n x_i^2,\\
 G_d(\mathbf x,w)&=f(\mathbf x)+(w-S)
                     \bigl(M(w^2+S)+d\bigr),
 \qquad f=\sum_\alpha f_\alpha\mathbf x^\alpha .
\end{aligned}
\]
There is an explicit positive integer \(d\), polynomial in
the coefficients of \(f\) with integer coefficients depending
only on \(n\), for which the following statements hold.
\begin{enumerate}
\item The affine hypersurface \(G_d=0\) is smooth and geometrically
integral of degree four. No nonzero translation over
\(\overline{\Q}\) preserves it.
\item Over every unital subring \(R\) of the totally real
algebraic integers, the map
\(\mathbf x\mapsto(\mathbf x,S(\mathbf x))\) identifies
the zeros of \(f\) in \(R^n\) bijectively with the zeros of
\(G_d\) in \(R^{n+1}\).
\item The same graph sends rational points integral and smooth
modulo every prime of a prescribed finite set to rational
points with the same properties.
\end{enumerate}
The parameter in the proof is a uniform bound. It is not
designed to minimise the size of the coefficients.
\end{restated}

For example, start with \(x^2-1=0\). Both integral solutions
lift with \(w=2\), and there are no others, even after any
totally real extension of the integers. A second application
adds the coordinate \(1+1+4=6\). The finiteness of each such
fibre is the property that would be lost on taking a product
with an affine line. The explicit size bound for \(d\) is
given in \eqref{eq:bounds139}--\eqref{eq:parameter139}.

\subsection{The equations}

\begin{definition}\label{def:q121}
Fix a computable enumeration of programs. Let \(W_j(e)\)
denote the set of distinct nonnegative integers printed
by program \(j\) on input \(e\), with \(0\in\mathbb N\).
Work in a computable algebraic closure of \(\Q\).
For a number field \(E\), a finite set \(S\) of its
finite places and an algebraic extension \(K/E\), write
\(\mathcal O_{K,S}\) for the union of the rings of integers
of finite layers, with denominators allowed above \(S\).
Effective Northcott means that one can list all elements
up to any rational bound on absolute multiplicative height.
\end{definition}

For \(m\ge3000\) put
\begin{equation}\label{eq:q121}
\begin{aligned}
 B_i(m)&=m^2+i^2\quad(1\le i\le8),&
 B(m)&=3\prod_{i=1}^{8} B_i(m),\\
 f_m(X)&=X^3-mX^2-(m+3)X-1,&
 H_m(U)&=B(m) f_m(B(m)U).
\end{aligned}
\end{equation}
At the first entry use the fixed input
\begin{equation}\label{eq:first121}
           m=3001+147\big((j+e)^2+j\big)^2 .
\end{equation}
A partition by outputs means one nonempty finite set
of points for each distinct output, with no other
points. The sets are computable given the output for
the upper ring and for any indicated domain with
decidable membership.

With \(c=B(m)\) define
\begin{equation}\label{eq:plane121}
 P_m(T,Y)=Y^2+2c^2T^3Y+mc^3T^4+(m+3)c^2T^2+c .
\end{equation}
For \(r\ge3\) let \(\mathbf x=(x_1,\ldots,x_{r-2})\). Write
\[
 A_r=w\left(1+\sum_{i=1}^{r-2}x_i^2\right),\qquad
 V_{r,b}=(w+x_1w^2+b x_1^3)\prod_{i=2}^{r-2}(1+b x_i^3).
\]
An empty product equals one.

\begin{restated}{th:q121}

There is a computable totally real Galois extension \(L/\Q\)
with group \(\prod_{\mathbb N}C_2\). For every number field
\(E\) and finite \(S\), \(EL\) has effective Northcott, and
membership in \(EL\) and \(\mathcal O_{EL,S}\) is decidable.
The following equations give partitions by outputs with the
input rule \eqref{eq:first121}.
\[
\begin{array}{c|c|c}
 \text{equation}&\text{domain}&\text{degree}\\ \hline
 P_m(T,Y)=0 &\mathcal O_L^2&4\\
 A_r^2=H_m(T^2)&\mathcal O_L^r&6\\
 z^2=H_m(U)&\Z\times\mathcal O_L&3
\end{array}
\]
The first two assertions hold for every totally real \(E\)
with any ring \(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL}\)
in place of \(\mathcal O_L\), after a computable change of
the input polynomial depending on \(E\).

For arbitrary \(E,S\), any fixed \(r_0\ge3\) and
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}\), one
can compute an integer polynomial \(m=m(j,e)\) and a rational
prime \(b>8\), giving partitions for the following rows whenever
\(3\le r\le r_0\).
\[
\begin{array}{c|c|c}
 P_m(T,Y)=0&R^2&4\\
 V_{r,b}^2=b^2H_m(T^2)&R^r&6(r-2)\\
 z^2=H_m(U)&\mathcal O_{E,S}\times R&3 .
\end{array}
\]
All the displayed affine varieties are smooth and geometrically
integral. In each group there is a point with every coordinate
an ordinary integer except one quadratic algebraic integer in
\(L\). In the mixed row every last coordinate has degree two
over the ground field. The plane quartic has a unique singularity
at infinity, an ordinary cusp, and its normalisation has genus two.
\end{restated}

\begin{figure}[ht]
\centering
\(\begin{tikzcd}[column sep=huge,row sep=large]
(T,z)\in C_m\arrow[r,mapsto,"Y=z-B(m)^2T^3"]\arrow[d,mapsto,"U=T^2"']&
(T,Y)\in\{P_m=0\}\\
(U,z)\in\{z^2=H_m(U)\}&
(T,\mathbf 0,z)\arrow[ul,mapsto,"A_r=z"']
\end{tikzcd}\)
\caption{A point on the genus-two curve gives the mixed
cubic point when \(T\) is ordinary. The horizontal change
of variables is invertible over every ring in the theorem.}
\end{figure}

For example the inputs \((0,0)\) and \((0,1)\) give
\(3001\) and \(3148\). Modulo \(659\), one has
\(B(3001)89^2\equiv4\), a root of \(f_{3001}\),
whereas \(f_{3148}\) has no root. The example after the
proof combines this condition with another prime needed to
keep old solutions unchanged.

\subsection{Adding simultaneous local points}
Put \(P=P_m\), \(D=H_m(T^2)\), \(G=1+T^4+(1+T^2)Y^2\)
and \(s(A)=\sum a_i^2\) for the coefficients of \(A\).
For the next result use
\[
 \begin{aligned}
 U&=\operatorname{Res}_Y(P,P_TG_Y-P_YG_T),\\
 M&=2+s(P)+(1+s(U))^{12},\qquad F=P+X(1+MG),\\
 K&=(D(1)-1)(1+(T-1)^2)+T-1,\\
 F_r&=P+KY^2(X_1^2+\dots+X_{r-2}^2).
 \end{aligned}
\]
\begin{restated}{th:field122f}

Let \(L\) be the totally real multiquadratic extension of
Theorem~\ref{th:q121}. With the input \eqref{eq:first121},
each of the following equations gives a partition by outputs
in the indicated common ring, in the sense of
Definition~\ref{def:q121} and the paragraph after
\eqref{eq:first121}.
\[
 \begin{array}{c|c|c}
   \text{equation}&\text{domain}&\text{total degree in the unknowns}\\ \hline
   F=0&\mathcal O_L^3&5\\
   F_r=0,\ r\ge3&\mathcal O_L^r&6
 \end{array}
\]
Every input gives a smooth geometrically integral affine
hypersurface, quadratic in \(Y\), with infinitely many
rational points simultaneously integral and smooth at any
prescribed finite set of primes. In the first row the
hypersurface is rational and the indicated points are
Zariski dense. Each output has representatives with all
coordinates ordinary integers except \(Y\), which is
quadratic. For fixed ordinary integer values of the other
coordinates, there are either no integral solutions or
exactly two conjugate values of \(Y\).

The same conclusions hold over every ring
\(\mathcal O_L\subseteq R_0\subseteq\mathcal O_{EL}\) for
any totally real number field \(E\), after the computable
change of label polynomial from Theorem~\ref{th:q121}.
For the same totally real \(E\), one may also allow \(Y\) in any intermediate ring
\(\mathcal O_L\subseteq R_1\subseteq\mathcal O_{EL,S}\)
for a finite set \(S\) of places, keeping the other
coordinates in \(\mathcal O_{EL}\), or restricting them to
any subsets thereof containing \(\mathbb Z\).
The finite lists are computable given the output whenever
the domains have decidable membership.
\end{restated}

For instance put \(T=1,\ Y=1-c^2,\ X_1=1/Y\) and
all other added coordinates zero. Then
\[
             F_r=(Y+c^2)^2-D(1)+(D(1)-1)(YX_1)^2=0 .
\]
The coordinate \(X_1\) is integral at two and three
because \(6\mid c\). The derivative in \(T\) is odd and
the derivative in \(X_1\) is a unit at three, since
\(3\mid D(1)\). This one rational point works at both
primes, although \(X_1\) is not an algebraic integer.

\paragraph{The quartic surface.}
The last section lowers the surface degree to four while
preserving each integral point over the totally real rings.
We use a different equation and obtain the simultaneous
local points on one plane section. We do not assert rationality
for this surface.

Let \(m\ge3000\), \(m\equiv1\bmod3\), and put
\[
 \begin{aligned}
 c&=3\prod_{i=1}^8(m^2+i^2),&
 R(T)&=mc^3T^4+(m+3)c^2T^2+c,\\
 P(T,Y)&=Y^2+2c^2T^3Y+R(T).
 \end{aligned}
\]

Introduce the rational parameters
\[
 \begin{aligned}
 n&=4c^{10}+1,\qquad J=n^2+c,\qquad b=(J-2)/J,\\
 a&=cb(1+b)/2,\qquad t=c(1-b^2)/2,\qquad u=1-2t,\\
 k&=t^2+2at .
 \end{aligned}
\]
Use \(X\) as the new coordinate. With an integer
\(\lambda\ge J^{12}\) write
\[
 \begin{aligned}
 S&=1+T^2+Y^2,\qquad Z=X-S,\qquad A=X+a-u,\\
 B&=A^2+TA+\lambda T^2,\qquad
 F=kP+Z(B+k),\qquad \mathcal F=J^4F .
 \end{aligned}
\]
In particular
\[
   a=\frac{c(J-2)(J-1)}{J^2},\qquad
   t=\frac{2c(J-1)}{J^2}.
\]
Thus \(\mathcal F\) has coefficients in \(\Z[m,\lambda]\).

\begin{restated}{th:quartic137}
For \(m\equiv5\bmod7\) take \(\lambda=7J^{12}\).
For all \(m\) in the range above there is also an effective
integer polynomial choice of \(\lambda\), agreeing with this
choice modulo \(7\) when \(m\equiv5\bmod7\). Then the following
hold.
\begin{enumerate}
\item The surface \(\mathcal F=0\) is smooth and geometrically
integral, of degree four in \(T,X,Y\), quadratic in \(Y\).
\item Over every unital subring of the ring of totally real
algebraic integers, forgetting \(X\) gives a bijection of
its points with the solutions of \(P(T,Y)=0\). The inverse
inserts \(X=1+T^2+Y^2\).
\item Given any finite set of rational primes, infinitely many
rational points of this surface are simultaneously integral
with nonvanishing gradient modulo all the specified primes.
\end{enumerate}
\end{restated}

For \(m=3001\) the reductions of \(m,c,J,a,t,u,k\)
modulo seven are \(5,2,6,5,6,3,5\). For instance
\(c=3\prod_{i=1}^8(m^2+i^2)\equiv2\), so
\(n=4c^{10}+1\equiv2\) and \(J=n^2+c\equiv6\).
The same calculation applies to every first-entry input
in \eqref{eq:first121}. The two real intervals in
\eqref{eq:regions137} force the integral coordinate
\(X=1+T^2+Y^2\). Thus each output set keeps its cardinality.
\paragraph{A single quadratic coordinate.}
The higher-dimensional construction in
Corollary~\ref{cor:high137} has a free coordinate \(W_1\)
in four variables. Apply \(W_1=Y+W\) and denote the
resulting quartic by \(\mathcal G_m(T,X,W,Y)\).
Write \(\mathcal D(L)\) for the quadratic integers of
degree exactly two in \(L\) and take the label
\eqref{eq:first121}.
\begin{restated}{th:single137}
The equations \(\mathcal G_m=0\) give partitions by outputs
on \(\Z^3\times\mathcal O_L\). The same points are obtained
on \(\Z^3\times\mathcal D(L)\). Each fixed triple of ordinary
integers admits either zero or two fourth coordinates, which
in the latter case are conjugate. The existence problem on
this family is computably enumerable complete, even for
a reduction with only finitely many solutions on every input.

More generally, the solution set is unchanged on
\(\mathcal O_{K_1}\times\mathcal O_{K_2}^2\times\mathcal O_L\)
for any totally real algebraic extensions \(K_1,K_2\) with
\(K_1\cap L=K_2\cap L=\Q\).
\end{restated}

At \(T=1\), the two conjugates have sum \(-2c^2\).
The graph therefore forces \(W=2c^2\) and
\(X=2+4c^4-2R(1)\), provided the two roots belong
to the specified field. Corollary~\ref{cor:inert137}
also treats a fixed pair of infinite integer rings
with relative field degree two.

\subsection{Why the construction stops at each step}

The cyclic cubics of Shanks and their classification by
Hoshi distinguish inputs. Richert's sieve leaves at most
seven extra primes, so one of eight quadratic factors still
gives a finite list by the effective bounds of B\'erczes,
Evertse and Gy\H{o}ry. Levin's theorems restrict new points
on the genus-two curve and on a second family of plane
cubics. The exceptional points in these theorems need
never be computed. Each candidate layer can be tested,
and the proof shows that only finitely many distinct
candidates can fail.

\section{Integral points in quadratic extensions}

We use Shanks' cyclic cubic fields \(K_m\), the splitting
fields of \(f_m\). The only possible rational roots
\(\pm1\) fail and
\(\operatorname{disc} f_m=D(m)^2\) with
\(D(m)=m^2+3m+9\). The three roots are real and
\(K_m\) has degree three. For \(m\ge3000\) the fields
are pairwise distinct by the classification of Okazaki
as proved by Hoshi~\cite{Shanks118,Hoshi118}.

The identity
\begin{equation}\label{eq:shift121}
 P_m(T,Y)=(Y+c^2T^3)^2-H_m(T^2)
\end{equation}
identifies our quartic with \(C_m\colon z^2=H_m(T^2)\)
by an automorphism of the affine plane over \(\Z\).
The sextic is separable, since \(f_m(0)=-1\) and \(f_m\)
is separable. Thus \(C_m\) is smooth and geometrically integral,
with smooth completion of genus two. At infinity the plane
quartic cuts out \(T^3(2c^2Y+mc^3T)=0\). The simple point
is smooth. In the chart \(Y=1\) with homogenising variable
\(h\), the equation at the other point starts with
\(h^2+2c^2T^3\), with remaining terms of order at least four.
The double tangent meets the branch with multiplicity three,
giving an ordinary cusp.

Fix a number field \(J\) and allow a finite set of denominator
places. The effective hyperelliptic bound of B\'erczes, Evertse
and Gy\H{o}ry~\cite[Theorem 2.2]{BEG} lists all such integral
points on \(C_m\) and on the mixed cubic \(z^2=H_m(U)\)
over \(J\). Here and below one can determine the points at
a zero of the right side by a direct root test.

Only finitely many quadratic extensions of \(J\) give an
integral point on \(C_m\) with \(T\notin J\).
Indeed the two points at infinity on its smooth completion
are rational over \(J\) because the leading coefficient is
\(c^4\). Affine integral points are integral relative to
this boundary after a fixed enlargement of the places.
This follows by extending the affine model and its identification
with the open of the completion away from finitely many places.
Levin~\cite[Theorem 5.5]{Levin109} puts all but finitely
many points of degree at most two in fibres over rational
values of maps to \(\mathbb P^1\) of degree at most two
defined over \(J\). Each such map differs from \(T\) by
a fractional linear transformation over \(J\). Indeed a
degree-two fibre has at least two sections and hence is
canonical by Riemann--Roch in genus two. The complete
canonical pencil has dimension one. A map of degree one
is impossible. This proves the finiteness assertion.
For the mixed cubic we require \(U\) to lie in the fixed
ground ring throughout.

\subsection{Adding coordinates in a totally real field}

Fix a nonzero integral value \(z\) in a totally real field
and solve \(A_r=z\) in algebraic integers of any totally real
finite extension \(J\) of that field. At every embedding
\(\sigma\), each \(\max(1,|\sigma x_i|^2)\) is bounded by
\(1+\sum|\sigma x_j|^2\). Taking products and using
\(|N_{J/\Q}w|\ge1\) gives
\begin{equation}\label{eq:real121}
 H(x_i)^2\le |N_{J/\Q}z|^{1/[J:\Q]}\le H(z)
\end{equation}
for the absolute multiplicative height \(H\). The bound is
independent of \(r\). The \(x_i\) determine \(w\), so there
is an effective finite list for each \(r\) in a fixed layer.
Setting every \(x_i=0\) gives \(w=z\). This argument will
apply to all the points we retain, since we shall exclude
the fields containing a root of \(f_m\) for their own labels.

\subsection{Cubic equations over general rings of integers}

Let \(J\) be a number field, and let a prime \(b>8\),
\(b\equiv-1\bmod4\), be unramified in \(J\), with no
denominators allowed over \(b\). All integrality conditions
in this subsection allow a fixed finite set of other places
and all their extensions. Put
\[
 \theta(X)=1+bX^3,\qquad W(w,u)=w+uw^2+bu^3 .
\]
To solve \(V_{r,b}=bz\) for nonzero integral \(z\), we first
list the possible \(x_i\) with \(i\ge2\), then solve
\(W(w,u)=\alpha\) for the remaining target. We need two
different finiteness statements for these operations.

\begin{lemma}\label{lem:factor121}
For nonzero integral \(\beta\in J\), the integral \(v\in J\)
with \(\theta(v)\mid\beta\) can be listed effectively. Only
finitely many quadratic extensions give any new such \(v\).
\end{lemma}
\begin{proof}
Let \(J_0\) split \(\theta\) over \(J\) and write \(a_i\)
for the three roots. They are conjugate over \(J\) by
Eisenstein applied to \(X^3+b\). Outside a fixed enlargement
of the allowed places by the supports of \(b,\beta\) and
the differences of the roots, each \(v-a_i\) is a unit.
Over \(J_0\) use
\((v-a_1)-(v-a_2)=a_2-a_1\) and the effective two-term
unit equation~\cite[Corollary 1.2]{EGunits}, then test
the original conditions.

Discard the finitely many quadratic subfields over \(J\)
inside \(J_0\). In every other quadratic extension a new
\(v\) and its conjugate \(v'\) remain conjugate over \(J_0\).
Apply Levin~\cite[Theorem 4.3(b)]{Levin109} over \(J_0\)
to the projective line with the three roots and infinity
removed. Apart from finitely many exceptions, \(v,v'\)
form a fibre of a degree-two map whose zero and pole fibres
together contain all four removed points. Thus one special
fibre consists of infinity and some \(a_i\), and the other
of the remaining \(a_j,a_k\). The monic quadratic
\(M(X)=(X-v)(X-v')\) lies in their pencil, so
\[
       M(a_i)=(a_i-a_j)(a_i-a_k).
\]
Since \(M\in J[X]\), transitivity gives this equality at
all three roots. Then \(M\) agrees with the derivative
of \(\prod(X-a_i)\) at three points. Their leading
coefficients are one and three, an impossibility.
\end{proof}

\begin{lemma}\label{lem:cubic121}
Suppose \(\alpha\in J^\times\) is integral and has positive
valuation at all places over \(b\). Integral solutions of
\(W(w,u)=\alpha\) in \(J\) can be listed effectively.
Only finitely many quadratic extensions of \(J\) give
such a solution with \(u\notin J\).
\end{lemma}
\begin{proof}
One has
\begin{equation}\label{eq:dis121}
 (1+2uw)^2=D_\alpha(u),\qquad
 D_\alpha(X)=1+4\alpha X-4bX^4 .
\end{equation}
The reciprocal \(X^4+4\alpha X^3-4b\) is Eisenstein
at each place above \(b\). Thus \(D_\alpha\) is separable.
For \(u\ne0\) use the effective quartic bound~\cite[Theorem 2.2]{BEG}
and recover \(w\), testing integrality. At \(u=0\) take
\(w=\alpha\).

The plane cubic is smooth where \(u\ne0\) by
\eqref{eq:dis121} and at \(u=0\) by the derivative in \(w\).
The line at infinity cuts it transversally at
\[
 O=[1:0:0],\qquad P_\pm=[\pm\sqrt{-b}:1:0]
\]
in coordinates \([w:u:h]\). It is a smooth plane cubic,
hence geometrically integral of genus one. The two latter
points are conjugate over \(J\) by unramifiedness at \(b\).
Extend the base to \(J_1=J(\sqrt{-b})\) and omit this one
quadratic extension. Every other new pair remains conjugate
over \(J_1\). By Levin~\cite[Theorem 4.3(b)]{Levin109}
with three boundary points, all but finitely many pairs are
fibres of degree-two maps sending the boundary into two
values. Two boundary points must therefore form one fibre.
If the third is \(R\), the pair plus \(R\) is linearly
equivalent to the hyperplane divisor. Every member of
this system is cut by a line, since the three linear
coordinates give its full space of sections.
The line through the pair is defined over \(J\). If it
contains one of \(P_\pm\), it contains both and would be
the line at infinity. It therefore passes through \(O\),
so \(u\) lies in \(J\). This proves the assertion.
\end{proof}

For a fixed \(z\) and \(3\le r\le r_0\), apply
Lemma~\ref{lem:factor121} to \(\beta=bz\) for every
extra coordinate. Keep the tuples for which
\(\alpha=bz/\prod_{i=2}^{r-2}\theta(x_i)\) is integral.
Each factor is a unit above \(b\), so every remaining
target satisfies Lemma~\ref{lem:cubic121}. Keep even the
targets for which there is no solution. When \(u\) remains
in the old field, a new \(w\) is still possible in
\eqref{eq:dis121}. The next step addresses this case.

\section{Prescribing the ramified primes}
\subsection{Primes that preserve a cubic fibre}

\begin{lemma}\label{lem:old121}
Under the hypotheses of Lemma~\ref{lem:cubic121}, let \(m\)
be any selected label, and put \(g_m(t)=f_m(B(m)t^2)\).
There are effectively searchable, arbitrarily large rational
primes \(q\) splitting completely in the normal closure of
\(J\), at which \(g_m\) splits simply and \(D_\alpha\)
has no root at some place of \(J\) over \(q\).
\end{lemma}
\begin{proof}
Take a finite Galois extension of \(\Q\) containing \(J\)
and the splitting fields of both polynomials, and fix a
place over \(b\). Its inertia acts trivially on the normal
closure of \(J\), since every local conjugate is unramified.
It acts on the splitting field of \(g_m\) through a group
of order dividing three. Indeed \(b\nmid B(m)\), as
\(-1\) is a nonsquare and \(b>8\). Over the cyclic cubic
\(K_m\) we adjoin square roots of units \(\rho/B(m)\)
for the three roots \(\rho\) of \(f_m\), which gives only
unramified local extensions at this odd prime.

On the four roots of the reciprocal of \(D_\alpha\) inertia
acts transitively, by total ramification of the Eisenstein
root field over the completion of \(J\). Wild inertia acts
trivially since \(b>8\), and the tame image is cyclic.
Choose an element acting by a four-cycle and take its cube.
It still acts by a four-cycle, and now fixes all roots of
\(g_m\). Chebotarev~\cite{Cheb51} supplies primes with this
Frobenius class. Choosing a place upstairs with the specified
representative gives the required place of \(J\), after
excluding the finitely many bad primes of the reductions.
All the conclusions can be tested directly.
\end{proof}

If a quadratic extension is ramified at the indicated place
and \(u\) is old and integral there, then \(D_\alpha(u)\)
is a unit. At an odd place its square root cannot generate
a ramified extension. Thus \eqref{eq:dis121} gives no new
\(w\) there, with \(u=0\) handled separately.
These primes need not be \(-1\bmod4\). We choose them
\emph{before} computing the finite list below.

\subsection{A finite list with eight factors}

\begin{lemma}\label{lem:list121}
Fix \(M\ge3000,H_0>0\) in \(\Z\), and consider labels
\(l=M+H_0 v^2\) with \(v\in\mathbb N\). Let \(\Sigma\) be a finite set of primes
containing all those dividing \(6\prod_{1\le i<j\le8}(j^2-i^2)\).
There is a computable finite list containing all labels
admitting a point on \(z^2=H_l(U)\) integral away from
\(\Sigma\) in a number field with the following restriction.
Outside \(\Sigma\) its ramified primes are among a set
of primes \(q>8\) congruent to \(-1\bmod4\) together
with at most seven arbitrary primes. Neither set has to
be known to compute a list containing the labels.
\end{lemma}
\begin{proof}
No prime of the first kind divides \(l^2+i^2\). Each of
the seven others outside \(\Sigma\) divides at most one
factor. For some \(i\) every prime outside \(\Sigma\)
dividing \(l^2+i^2\) is unramified, divides no other
factor and sees \(f_l(B(l)U)\equiv-1\). Its valuation
in that factor must be even, by the square equation.
Consequently
\[
       (M+H_0v^2)^2+i^2=d y^2,\qquad
       0<d\mid\prod_{p\in\Sigma}p,\qquad y\in\Z .
\]
The quartic in \(v\) has four distinct roots. Apply the
effective bound~\cite[Theorem 2.2]{BEG} to all \(i,d\).
The square in the label rule is essential to this argument
with just one surviving factor.
\end{proof}

\subsection{Separating the families of inputs}

An entry specifies \(E,S,r_0\) with \(r_0\ge3\). At the
first entry take \(\Q,\varnothing,4\). In the totally real
integral case the construction with \(A_r\) will work for
all lengths at once.

We need
separate sets of labels even when a base field contains
cyclic cubic fields. Put \(F=\Q(\zeta_3)\).

Write
\(\lambda=3\zeta_3\), so \(D(m)=(m-\lambda)(m-\bar\lambda)\).
For the \(i\)-th entry let \(N_i^*\) be the normal closure of
\(E_i F\) over \(\Q\). We choose positive integers \(M_i,H_i\)
and a prime \(p_i^*>5\) such that the labels
\begin{equation}\label{eq:family121q}
                      m=M_i+H_i u^2,\qquad u\in\mathbb N,
\end{equation}
have the following properties.
\begin{enumerate}
\item \(p_i^*\) is unramified in \(N_i^*\),
ramified in every \(K_m\) of family \(i\) in the range
\(m\ge3000\), and unramified in all the other families.
\item For each cyclic cubic subfield of \(N_i^*\) over
\(\Q\) there is a prime inert in that subfield and
split completely in every \(K_m\) in family \(i\).
\end{enumerate}
These conditions separate different families at the primes used below.

For the inductive choice keep the square classes
\[
     \delta_i=(\lambda-M_i)/H_i,\qquad
     \bar\delta_i=(\bar\lambda-M_i)/H_i
\]
jointly independent in \(F^\times/F^{\times2}\).
Given the earlier families, take \(p_i^*\) split in \(F\)
such that all the previous classes reduce to nonsquares
at a place above it. Chebotarev gives such primes in the
multiquadratic extension by simultaneous sign change.
One can apply it over \(F\) and keep only degree-one
primes. Avoid the preceding constants, their prime supports,
all earlier auxiliary primes of this construction and the
primes ramified in \(N_i^*\). Thus \(D(m)\) is a unit at
\(p_i^*\) for every earlier family, since its vanishing
would make one of those nonsquares a square.

For each cyclic cubic subfield of \(N_i^*\) choose a
different fresh prime greater than three inert in it.
Require \(m\equiv-3/2\) at these primes. This is a split
specialisation since \(f_{-3/2}(1)=0\) and \(D(-3/2)=27/4\)
is a unit there. At \(p_i^*\) require \(p_i^*\Vert D(m)\)
by prescribing a lift of one simple root modulo \((p_i^*)^2\).
At each earlier \(p_j^*\) require \(m\equiv0\), giving
a unit discriminant. Add \(m\equiv1\bmod3\). Let \(H_i\) be a common multiple
of these moduli. At another fresh prime \(v_i>5\) split
in \(F\), avoiding \(H_i\) and every earlier square-class
support, impose \(v_i\Vert D(M_i)\). Take \(M_i\ge3000\)
by the Chinese remainder theorem satisfying this additional
requirement and all the requirements on \(m\).
At the two places over \(v_i\) the new pair of square
classes has valuation vectors \((1,0),(0,1)\) in some
order. This proves the induction.
Finally \(p_i^*\Vert D(m)\) forces ramification.
Locally \(f_m(Z+\zeta_3)\) is Eisenstein when
\(m\equiv3\zeta_3\), since \(f_m(\zeta_3)=m-3\zeta_3\)
and \(f_{3\zeta_3}(Z)=(Z-\zeta_3)^3\).
Use the conjugates in the other case. Unit discriminant
elsewhere at the prescribed primes gives unramifiedness.
This proves both assertions.

Thus \(M_i\equiv1\bmod3,\ 3\mid H_i\).
All the auxiliary primes used in the construction of the
families are greater than three. To begin, use
\(M_0=3001,H_0=147,\ p_0^*=7\). Indeed
\[
              D(3001)=7\cdot37\cdot34807.
\]
The valuations of the two initial square classes at the
places over seven are \((-1,-2)\) and \((-2,-1)\), up to
ordering. This gives the required independence directly.

Suppose the selected label is \(m\) and we want to exclude
another label \(l\) belonging to entry \(i\). For each
such \(l\) we can effectively find arbitrarily large primes
\(q\) with
\begin{equation}\label{eq:prime121}
\begin{gathered}
 q\equiv-1\bmod12,\qquad B(m)\text{ a nonzero square modulo }q,\\
 f_m\text{ split with distinct roots},\qquad
 f_l\text{ irreducible modulo }q,\\
 \operatorname{Frob}_q|_{N_i^*}\text{ conjugate to complex conjugation}.
\end{gathered}
\end{equation}
Here and below avoid the finite set of ramified primes in
the indicated fields and the primes of the two discriminants.
In fact \(K_l\not\subset N_i^*K_m\). In different families
this follows from ramification at \(p_i^*\). In one family
the intersection \(N_i^*\cap K_lK_m\) is trivial. Otherwise
it contains a cyclic cubic which would both split and be
inert at its designated prime, since the two distinct
cyclic cubics generate an elementary abelian extension.
Adjoining \(\zeta_{12},\sqrt{B(m)}\) to \(N_i^* K_m\)
does not change the noncontainment by the power of two
degree. Choose an automorphism trivial on this enlarged
field but nontrivial on \(K_l\). Multiply it by complex
conjugation, which acts trivially on both cubic fields
and on the real square root. Chebotarev~\cite{Cheb51}
gives \eqref{eq:prime121}. In particular, over \(q\)
the residue degrees in the compositum of \(E_i\) with
any unramified multiquadratic field divide two.
For an extra prime with no label to exclude one can use
complex conjugation alone.

\begin{lemma}\label{lem:sieve121}
Let \(m\equiv1\bmod3\) be a label. Fix a finite nonempty
set of distinct primes \(q>8\) at each of which \(g_m\)
has a simple root and \(B(m)\) is a unit. Let \(Q=\prod q\).
For a fixed squarefree integer \(D>0\) coprime to \(Q\)
there are arbitrarily large positive \(t\), found by search,
such that
\begin{equation}\label{eq:almost121}
 D\mid t,\qquad g_m(t)=Qd,\quad
 d>0,\quad (d,Q)=1,\quad\Omega(d)\le7 .
\end{equation}
Here \(\Omega\) counts prime factors with multiplicity.
\end{lemma}
\begin{proof}
The polynomial \(g_m\) is irreducible of degree six.
Indeed \(K_m\) is unramified at three by the unit discriminant.
For every root \(\rho\) of \(f_m\), \(X^2-B(m)/\rho\)
is Eisenstein there, since \(3\Vert B(m)\) and \(\rho\)
is a unit. A root of \(g_m\) generates the cubic field
through its square and has degree two over that field.

At each \(q\) lift the simple root modulo \(q^2\) so that
the valuation is exactly one. Combine these lifts with
\(t_0\equiv0\bmod D\). The polynomial
\[
                G(v)=g_m(t_0+DQ^2v)/Q
\]
has integer coefficients, is irreducible over \(\Q\)
and has no fixed prime divisor. At primes dividing \(Q\)
it is a nonzero constant modulo the prime. At primes of
\(D\) the numerator is \(-1\) modulo the prime. Elsewhere
the argument can be made zero modulo the prime.
Richert's weighted sieve~\cite[(12.41)--(12.46)]{Richert120}
gives infinitely many positive \(v\) with at most \(6+1\)
prime factors in the value. The leading coefficient is
positive, and we need no uniform bound on the first success.
\end{proof}

\section{The construction of the field}
\begin{theorem}\label{th:q121}
There is a computable totally real Galois extension \(L/\Q\)
with group \(\prod_{\mathbb N}C_2\). For every number field
\(E\) and finite \(S\), \(EL\) has effective Northcott, and
membership in \(EL\) and \(\mathcal O_{EL,S}\) is decidable.
The following equations give partitions by outputs with the
input rule \eqref{eq:first121}.
\[
\begin{array}{c|c|c}
 \text{equation}&\text{domain}&\text{degree}\\ \hline
 P_m(T,Y)=0 &\mathcal O_L^2&4\\
 A_r^2=H_m(T^2)&\mathcal O_L^r&6\\
 z^2=H_m(U)&\Z\times\mathcal O_L&3
\end{array}
\]
The first two assertions hold for every totally real \(E\)
with any ring \(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL}\)
in place of \(\mathcal O_L\), after a computable change of
the input polynomial depending on \(E\).

For arbitrary \(E,S\), any fixed \(r_0\ge3\) and
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}\), one
can compute an integer polynomial \(m=m(j,e)\) and a rational
prime \(b>8\), giving partitions for the following rows whenever
\(3\le r\le r_0\).
\[
\begin{array}{c|c|c}
 P_m(T,Y)=0&R^2&4\\
 V_{r,b}^2=b^2H_m(T^2)&R^r&6(r-2)\\
 z^2=H_m(U)&\mathcal O_{E,S}\times R&3 .
\end{array}
\]
All the displayed affine varieties are smooth and geometrically
integral. In each group there is a point with every coordinate
an ordinary integer except one quadratic algebraic integer in
\(L\). In the mixed row every last coordinate has degree two
over the ground field. The plane quartic has a unique singularity
at infinity, an ordinary cusp, and its normalisation has genus two.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:q121}]
Start with \(B=\Q\), using the letter without an argument
for the current multiquadratic layer. Enumerate the entries,
adding one per stage. For an entry with index \(i\) assign
\[
        m=M_i+H_i\big(h_i+(j+e)^2+j\big)^2 .
\]
The polynomial is injective on pairs in \(\mathbb N^2\).
After removing the outer square and \(h_i\), the integer
square root recovers \(j+e\), and then \(j\) is determined.
The inverse on its range and the range test are effective.
At assignment use Lemma~\ref{lem:list121} with the ramification
of \(E_i B\) and the rational support of \(S_i\) included in
\(\Sigma\). Take \(h_i\ge0\) so large that every assigned label
exceeds the entire list. Thus neither curve has a point at
any assigned label over the current upper ring. At the first
entry we take \(h_0=0\) by the obstruction at three.
From assignment on, \(E_iB\) never contains \(K_l\) for
any of its labels \(l\). Indeed \(K_l\) ramifies at \(p_i^*\)
and is not contained in \(E_i\), and the further extension
has degree a power of two. In particular \(H_l\) has no
zero in any of the layers under consideration.

At assignment also choose a prime \(b_i>8\) congruent to
\(-1\bmod4\), unramified in \(E_i B\) and away from
the rational support of \(S_i\). Use \(b_0=11\) at the
first entry. At every later extension require \(t\) divisible
by all active \(b_i\). Then \(g_m(t)\equiv-1\bmod b_i\)
and \(b_i\nmid B(m)\), so all the required unramifiedness
conditions persist.

Dovetail the assigned programs and serve each new distinct
output for its entry and input once in a fair queue, at most
one per stage. For the selected label \(m\) and extension
step \(s\), seek
\begin{equation}\label{eq:step121}
        a=H_m(t^2)>0,\qquad B'=B(\sqrt a).
\end{equation}
For an active entry put \(J_i=E_iB\). Before the step there
are only finitely many previously populated labels in all
active entries together. We keep their upper-ring points
on \(C_l\) and the mixed cubic, with their prescribed
coordinate restrictions. For each \(C_l\)-point we also
keep all lists and targets for \(V_{r,b_i}=b_i z\) described
after Lemma~\ref{lem:cubic121}, up to the entry's bound
\(r_0\). At the first step these lists are empty.

Begin \(\Sigma\) with the support of \(B(m)\), all active
\(b_i\), all rational denominator and ramification primes
of the active \(J_i\) and the fixed primes of
Lemma~\ref{lem:list121}. For each old cubic target \(\alpha\)
choose a distinct prime outside this set by
Lemma~\ref{lem:old121}, and then include all those primes in
\(\Sigma\). Now compute the finite list of Lemma~\ref{lem:list121}
for each active family. Keep only labels in its assigned
range and add \(m\) if necessary. For each retained \(l\ne m\)
take a different prime outside \(\Sigma\) as in
\eqref{eq:prime121}. Take a further prime \(p_s>2^{100s}\)
outside \(\Sigma\) with the same conditions on \(m\) but no
excluded label, subject also to the height condition below.
These latter primes give simple roots of \(g_m\), since
the three distinct roots of \(f_m\) have product one,
so at least one is a square and \(B(m)\) is a square unit.

Use Lemma~\ref{lem:sieve121} with all three groups of
prescribed primes, including the primes for old targets,
and \(D\) the product of the distinct active \(b_i\).
Each prescribed prime divides \(a\) exactly once.
Thus every \(J_i'=E_iB'\) is quadratic over \(J_i\),
totally ramified at every place above each prescribed
prime. Outside \(\Sigma\), apart from the prescribed
primes congruent to \(-1\bmod4\), at most seven primes
can ramify. Hence every assigned label with an upper-ring
point on either curve after the step occurs on our list.

Reject a candidate if any of the following changes occurs.
All tests use the allowed denominator places.
\begin{enumerate}
\item For any retained label, including \(m\), a point on
\(C_l\) appears with \(T\notin J_i\).
\item For any old \(C_l\)-point a new \(v\notin J_i\)
appears with \(\theta(v)\mid b_i z\), using \(b_i\) in
\(\theta\).
\item For any retained old cubic target a new solution of
\(W(w,u)=\alpha\) appears with \(u\notin J_i\).
\end{enumerate}
Each test is effective by the finite-layer algorithms.
If all tests pass then every old \(V_{r,b_i}\) decomposition
problem is unchanged. Indeed all possible extra factors are
old, divisibility of old elements descends by valuations,
and every possible remaining target was retained. For old
\(u\), the corresponding prime from Lemma~\ref{lem:old121}
prevents a new \(w\).

For the totally real entries without denominators we need
to protect the \(A_r\) decompositions as well. For
\(\alpha\in E_iB'\setminus E_iB\) and the nontrivial
relative automorphism \(\sigma\) one has
\((\alpha-\sigma\alpha)^2=a w^2\) with
\(w\in(E_i B)^\times\). The valuation at every place
over \(p_s\) in \(E_i B\) is odd, possibly negative.
Writing \(h=\log H\), the product formula and the height
inequality for a sum give
\[
  \log p_s\le 2h((\alpha-\sigma\alpha)^2)
                       \le 8h(\alpha)+4\log 2 .
\]
Indeed the absolute local logarithms above \(p_s\)
alone contribute at least \(\log p_s\), since \(p_s\)
is unramified in the old field. Take \(p_s\) large
enough to exclude all new elements of height at most
\(\max(1,H(z)^{1/2})\) for the finitely many old points
of those entries. This protects all lengths of the
decompositions in \eqref{eq:real121} at once.

All rejections exclude just finitely many quadratic extensions
of each \(J_i\), by the genus-two argument and
Lemmas~\ref{lem:factor121} and~\ref{lem:cubic121}.
On rejection increase \(p_s\), avoiding ramification of every
previously rejected compositum at this step. The old target
primes and the label list remain unchanged. Redo the sieve.
The resulting quadratic extensions are distinct for each
active entry, so the search terminates. This reasoning
requires no effective exceptional set in Levin's theorems.

We now prove that no label \(l\ne m\) gains any solution.
Only retained labels need to be considered. On the first
curve \(U\) is already in \(E_i\) by the domain restriction.
On the other curve \(T\) belongs to \(E_iB\) by acceptance.
Thus in either case a new point would require a new
\(z\) with square in \(E_iB\). It would generate the
quadratic extension, ramified at the prime \(q\) chosen
for \(l\). At any place over this odd prime the right
hand side is integral and must vanish in the residue
field, since adjoining a square root of a unit is
unramified. But \(q\nmid B(l)\) by \(q\equiv-1\bmod4\)
and \(q>8\), and \(f_l\) has no root in a residue field
of degree one or two. This is a contradiction.
The protection of old decompositions completes the
exclusion for all rows.

For the selected label take \(U=t^2,\ T=t,\ z=\sqrt a\).
They give new points on both curves. In the quartic model
take \(Y=z-B(m)^2t^3\). In the other rows set every
\(x_i=0\), with \(w=z\) or \(w=b_i z\), respectively.
Conversely, a solution in the \(V\) row gives an upper-ring
point on \(C_m\), since \(z=V_{r,b_i}/b_i\) has integral
square away from \(S_i\) and hence is itself integral there.
This argument is made in the upper ring, before intersection
with any smaller ring. All new points are obtained by
subtracting the old finite lists from the new ones.
For the real case \eqref{eq:real121} makes this operation
effective separately for any requested \(r\). Simulation
finds the step of a given output.

Replace \(B\) by \(B'\) and continue. There are infinitely
many requests, and the new square class at every step
is independent by the extra prime. The resulting union
\(L\) is totally real, Galois and has the asserted group.
Every solution over the upper ring occurs at a finite
stage. The preceding height inequality bounds the layer
needed to list all elements up to any fixed height after
assignment of the base field. In a finite layer an element
of degree \(d\) and height at most \(H_0\) has primitive
minimal polynomial with coefficients at most \(2^dH_0^d\)
in absolute value, by expansion into linear factors.
Thus a finite search suffices. Membership follows by
using a height bound for the element under test, and
integrality away from \(S\) by checking denominators
in a layer containing it.

For the ground restriction on \(U\), the square \(z^2\)
belongs to \(E_i\), but \(z\notin E_i\) since otherwise
the point would already exist at assignment. Indeed
integrality away from the given places descends to
the subfield. This proves the degree assertion, also
over \(\Q\) for ordinary first coordinates. Intersect
each upper-ring group with the indicated smaller domain.
The prescribed points survive in each case, since their coordinates lie in the indicated lower rings. Testing membership
gives the effective assertion wherever required.

It remains to check the geometry of the rows with more
coordinates. At a zero of \(H_m(T^2)\) its derivative
in \(T\) is nonzero. Away from the zeros the \(A_r\)
row has nonzero derivative in \(w\). In the \(V_{r,b}\)
row, a critical point away from zero must have \(x_i=0\)
for \(i\ge2\), since \(\theta'(x_i)=0\). The other
equations give
\[
 u=x_1,\qquad w=-1/(2u),\qquad 12bu^4=-1,\qquad
 W=-1/(3u).
\]
At any valuation over \(b\) normalised by \(v(b)=1\)
we get \(v(W)=1/4\). But a critical \(T\) of \(H_m(T^2)\)
is integral there since its derivative has leading
coefficient \(6B(m)^4\), a unit. Thus
\(v(b^2 H_m(T^2))\ge2\), inconsistent with \(v(W^2)=1/2\).

Over an algebraic closure of the constants, the open part
of the \(A_r\) row where its multiplier is nonzero is an
open of \(C_m\times\mathbb A^{r-2}\). Its complement has
smaller dimension, since it requires both a zero of the
multiplier and a zero of \(H_m(T^2)\). In the \(V\) row
introduce \(z=V_{r,b}/b\) and work first where the extra
factors \(\theta\) are nonzero. Project to \(C_m\) and
the extra \(x_i\) with \(i\ge2\). Every fibre has dimension
one and the geometric generic fibre is a smooth plane
cubic with its three points at infinity removed. Indeed
the target varies and \(W\) has just the finite critical
values computed above. Hence there is only one component
dominating the base, and constant fibre dimension excludes
vertical components of full dimension. The remaining locus
again requires a zero of an extra factor and a zero of
\(H_m(T^2)\). This proves geometric integrality. The
mixed cubic is smooth and geometrically integral by the
separability of \(H_m\). The degrees follow by expansion.
\end{proof}

\begin{example}\label{ex:q121}
Take \(m=3001,\ l=3148\) from \eqref{eq:first121}.
As a separate test of an old cubic target take
\(J=\Q,\ b=\alpha=11\). The following two rows use
\(g_m(t)=f_m(B(m)t^2)\).
\[
\begin{array}{c|r|c|r|r|r}
 q&B(m)\bmod q&\text{roots of } f_m\bmod q&t&
 B(m)t^2\bmod q&g_m(t)\bmod q^2\\ \hline
 397&168&78,201,340&30&340&31363\\
 659&51&4,493,527&89&4&179248
\end{array}
\]
At 397 the polynomial \(1+44u-44u^4\) has no root.
At 659, \(f_l\) has no root. The last entries equal
\(79\cdot397\) and \(272\cdot659\). The simultaneous
congruences for \(t\) modulo the squares, together with
\(11\mid t\), give
\[
 t\equiv136973096051\pmod {752912535419}.
\]
In particular the prime \(397\equiv1\bmod4\) illustrates
why the primes for old targets enter \(\Sigma\) first.
These calculations test the congruences alone. They do
not certify acceptance of a field extension.
\end{example}
\begin{corollary}\label{cor:q121}
For every \(r\ge2\) the corresponding existence problem
over the common upper ring is computably enumerable complete.
Each computably enumerable subset of \(\mathbb N\) has
a finite-fold representation with the indicated degree.
The same statements hold for intermediate rings with decidable
membership. In one variable existence over such rings is decidable.
\end{corollary}
\begin{proof}
Fix a program printing exactly once if it accepts and never
otherwise. Membership is semidecidable by enumerating tuples.
For one variable, test all algebraic roots for membership,
handling the zero polynomial separately.
\end{proof}

The degrees for the common ring in three and four variables
are both six in the totally real integral case. With arbitrary
base field and denominators the degrees are six and twelve.
There is no implication here for unrestricted tuples in
\(\Z^3\) or \(\Z^4\). In fact \(m\equiv1\bmod3\), hence
\(3\Vert B(m)\) and \(f_m(B(m)U)\equiv-1\bmod3\) for
\(U\in\Z_3\). All rows have an obstruction over \(\Z_3\),
as will also follow from the change of variables below.

\section[Quadratic witnesses and simultaneous local points]{One quadratic witness and rational points integral at any finite set of primes}
\label{sec:field121f}

A quadratic equation in the last coordinate admits a lift which
preserves that coordinate on all integral points over totally real
fields. The lift has a second section with rational points integral
at any prescribed finite set of primes. This section is the same
for all inputs after completing the square. Its first coordinate
lies strictly between zero and one at every real embedding, so it
contributes no algebraic integral point over a totally real field.

\subsection{A conic with a bounded real projection}

Take \(A,B\in\mathbb Z[t]\) and put
\[
 P(t,Y)=Y^2+A(t)Y+B(t),\qquad D=A^2-4B .
\]
Suppose \(d=\deg D\ge3\) and \(2\deg A\le d\), with the usual
convention for the zero polynomial. No local condition or
separability hypothesis on \(D\) is needed. Write
\(b=2\lceil d/2\rceil\).

\begin{theorem}\label{th:lift121f}
For every \(r\ge3\) there is an effective integer polynomial
\(F(t,X,u_1,\ldots,u_{r-3},Y)\) of degree \(b+2\), quadratic in
\(Y\), with the following properties.
\begin{enumerate}
\item Over every subring of the algebraic integers in a totally
real algebraic extension of \(\mathbb Q\), the projection to
\((t,Y)\) gives a bijection from the zeros of \(F\) to the
zeros of \(P\). Its inverse inserts zero coordinates.
Alternatively one can prescribe exactly \(2^{r-3}\) lifts by
allowing the \(u_i\) to take the values zero and one independently.
\item The affine hypersurface \(F=0\) is smooth and geometrically
integral. For every finite set of rational primes there are
infinitely many rational points integral at all of them and
smooth modulo each of them.
\item In a polynomial family with fixed \(d\) and fixed parity
of \(A(0)\), the coefficients of \(F\) may be taken to be integer
polynomials in the parameters.
\end{enumerate}
\end{theorem}

\begin{proof}
Put \(h=r-3\). Use \(\epsilon=0\) for the bijection and
\(\epsilon=1\) for the other version. Take \(e=1\) if \(A(0)\)
is odd and \(e=2\) otherwise. Define
\[
 V(t)=e^2\big(1-(7t-2)^2\big),\qquad
 U=X(X-1)+\sum_{i=1}^h u_i(u_i-\epsilon).
\]
For a positive polynomial \(C(t)\) of degree \(b\) to be chosen,
our equation is
\begin{equation}\label{eq:lift121f}
 F=(2Y+A(t))^2-(1-X)D(t)-XV(t)+C(t)U=0 .
\end{equation}
We will take \(C(0)\) odd and, for all real \(t\), require
\begin{equation}\label{eq:dom121f}
          C(t)>1000(h+1)\big(1+|D(t)|+|V(t)|\big).
\end{equation}

First consider an integral solution over a totally real field.
All its coordinates belong to a finite totally real subfield.
At each embedding,
\[
 X^2-|X|-h/4\ \le U\le\frac{1+2|X|}{1000(h+1)} .
\]
Thus \(|X|<h+3\) and \(U<1/32\). For any nonzero algebraic
integer \(v\) in this subfield with all conjugates at least
\(-1/4\), its normalised trace is at least
\((\log 4-1)/4>1/32\). Indeed
\(4x-\log|x|\ge\log 4-1\) for real \(x\ge-1/4,\ x\ne0\),
and the average of the logarithms of the absolute values of
the conjugates is nonnegative by the norm. Apply this bound to
each nonzero summand of \(U\). The trace bound on \(U\) forces
every summand to vanish. If \(X=1\), then \(V(t)\ge0\) at
every embedding, so that \(1/7\le t\le3/7\) everywhere.
This contradicts the norm bound for \(t\). Thus \(X=0\), and
\eqref{eq:lift121f} reduces to \(4P(t,Y)=0\). The converse follows
by substitution, including the specified multiplicity.

For the rational points take \(X=1\), all \(u_i=0\), and put
\[
 s=\frac{2v}{1+v^2},\qquad w=\frac{1-v^2}{1+v^2},\qquad
 t=\frac{2+s}{7},\qquad Y=\frac{ew-A(t)}2 .
\]
Here \(s^2+w^2=1\). Choose ordinary integers \(v\) congruent
to two modulo seven and zero modulo two and every other
prescribed prime. At seven we have \(s\equiv-2\) and
\(w\equiv-3/5\not\equiv0\), so \(t\) is integral there.
At the other prescribed primes \(s\equiv0,\ w\equiv1\).
At two the integrality of \(Y\) follows from \(t\equiv0\)
and the parity of \(e\). At every prescribed odd prime
\(F_Y=4ew\) is a unit. At two,
\(F_X=D(t)-V(t)+C(t)\equiv1\). The Chinese remainder theorem
gives infinitely many such \(v\), and the nonconstant rational
function \(t\) gives infinitely many different points.

It remains to choose \(C\) so that the entire affine hypersurface
is smooth. We give a choice uniform in the input coefficients.
Let \(c\) be a positive odd integer such that \(E(t)=c+t^b\)
is relatively prime to \(D-V\). One explicit choice is
\[
     c=1+2\left(2+\sum_i ([t^i](D-V))^2\right)^b .
\]
All roots of \(D-V\) have modulus less than \(c^{1/b}\) by
the elementary root bound. Write \(C=nE\), temporarily treating
\(n\) as an indeterminate. With \(Z=2Y+A(t)\), a singularity
would require \(Z=0\). At a zero of \(C\) the derivative in
\(X\) is \(D-V\), which is nonzero. Elsewhere the derivatives
in \(u_i\) force \(u_i=\epsilon/2\). After this substitution
and \(Z=0\), the discriminant in \(X\) is
\[
 J(n,t)=(1+h\epsilon^2)n^2 E^2+2nE(D+V)+(D-V)^2 .
\]
At a double root in \(X\), the derivative in \(t\) can vanish
only if \(J_t=0\), by completing the square in \(X\).
As a polynomial in \(n\), \(J\) has coprime coefficients in
\(\mathbb Q[t]\) and discriminant
\[
       4E^2\big((D+V)^2-(1+h\epsilon^2)(D-V)^2\big)\ne0 .
\]
For \(h\epsilon^2=0\) the bracket is \(4DV\), and otherwise
the term of degree \(2d\) is nonzero. Thus \(J\) is squarefree
in \(\mathbb Q[n,t]\), hence in \(\mathbb Q(n)[t]\).
Its degree in \(t\) over \(\mathbb Q(n)\) is \(2b\).
The resultant \(W(n)=\operatorname{Res}_t(J,J_t)\), formed
with degrees \(2b,2b-1\), is a nonzero integer polynomial.
Write \(L=2+\sum_i(([t^i]D)^2+([t^i]V)^2)\).
Take
\[
      n=1+2\left(1000(h+1)L+2+\sum_j([n^j]W)^2\right).
\]
This odd integer is beyond the root bound for \(W\), and
\eqref{eq:dom121f} follows from
\(E(t)\ge\max(1,|t|^b)\) on the real line. The degree bounds
used in forming \(W\) are the same at every allowed input,
so the rule is polynomial in the indicated families.

Finally, over \(\overline{\mathbb Q}(t)\), the quadratic in
\(X\) obtained by setting \(Z=0\) and \(u_i=\epsilon/2\)
has nonzero discriminant. Hence the polynomial on the right
after solving for \(Z^2\) cannot be a square, even over an
algebraic closure of this function field. Monicity in \(Z\)
gives geometric integrality. The term \(n t^b X^2\) gives
degree \(b+2\).
\end{proof}

\subsection{Direct inputs and all arities}

The transfer also applies when the source is given by a polynomial
in the program and its input. We use only the global point sets
from Theorem~\ref{th:q121}. The rational points at the
prescribed places come from the same conic for every input.

\begin{theorem}\label{th:field121f}
There exists a single computable totally real multiquadratic
extension \(L/\mathbb Q\) with the following properties.
For each \(r\ge3\) there are two integer polynomials in
\(j,e\) and \(r\) unknowns of the indicated degrees in the
unknowns, both quadratic in the last coordinate.
\[
\begin{array}{c|c}
 \text{domain} & \text{total degree}\\ \hline
 \mathbb Z^{r-1}\times\mathcal O_L &6\\
 \mathcal O_L^r &8
\end{array}
\]
For each \(j,e\in\mathbb N\), the solutions partition into
nonempty finite sets indexed by the distinct outputs of \(W_j(e)\).
Every set contains a conjugate pair with ordinary integral
first coordinates and a last coordinate of degree exactly two.
On either row, fixing ordinary integral first coordinates gives
either no solution or exactly two conjugate quadratic last
coordinates. Every fibre is smooth and geometrically integral,
and for every finite set of primes there are infinitely many
rational points integral and smooth modulo all of them at once.

The same assertions hold for each totally real number field
\(E\) and every intermediate ring
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL}\), with
\(R\) in place of \(\mathcal O_L\) and a computable change of
the input polynomial depending on \(E\). In the first row one
can then allow the first \(r-1\) coordinates in \(\mathcal O_E\),
and the two last coordinates when present are conjugate of
degree two over \(E\). The assertion also holds for the first
row with a totally real field \(E\), the first \(r-1\)
coordinates in \(\mathcal O_E\), and any finite set \(S\) of
allowed denominator places in the last coordinate, with an
input polynomial computed for \(E,S\) and
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}\).
\end{theorem}

\begin{proof}
Use \(L\) of Theorem~\ref{th:q121}. Apply
Theorem~\ref{th:lift121f} to \(Y^2-H_m(t)\) and \(Y^2-H_m(t^2)\)
respectively with the input polynomial of that theorem. In the
first row \(d=3,\ b=4\), and in the second \(d=b=6\).
The second curve is integrally isomorphic to
\(P_m(t,Y)=0\) by \eqref{eq:shift121}. Both linear
coefficients in the chosen models vanish. We can choose either value of
\(\epsilon\), retaining the original lists with \(\epsilon=0\)
or allowing two choices per additional \(u_i\) with \(\epsilon=1\).
In particular the lists remain computable given an output
whenever the intermediate ring has decidable membership.
The projection argument uses only the integrality of
\(t,X,u_i\) and total reality of the field of the solution,
so it is unchanged for the stated mixed domains.
For each ordinary \(t\), a last coordinate satisfies a monic
quadratic over \(\mathbb Z\). The source has no ordinary
integral points. Hence the two values when present are
distinct and conjugate. The relative assertion in the first
row follows from the corresponding assertion for the cubic
of Theorem~\ref{th:q121}. The prescribed solutions in
that theorem supply the claimed pairs on both rows.
\end{proof}

In particular a program printing one value on acceptance gives
a finite-fold representation of any computably enumerable
subset of \(\mathbb N\) on both domains. Thus imposing smooth
integral solubility at every prime, even with the simultaneous
rational points above, leaves these existence problems
undecidable. The construction uses algebraic integers in at
least one position. It gives no undecidability result for a
tuple of ordinary integers alone.
\section[Locally soluble quintics and sextics]{Direct inputs with simultaneous local points in degrees five and six}
\label{sec:field122f}

The plane quartic of Theorem~\ref{th:q121} has no integral
point at three. We will preserve its integral solutions over
totally real fields while adding rational points that are
integral and smooth at any prescribed finite set of primes.
The degree drops from eight in the direct application of
Theorem~\ref{th:lift121f} to five in three variables and to
six in all higher arities. Both equations are quadratic in the last coordinate. The
quintic gives a rational surface.
For the sextic we use the quartic equation before completing
the square, so that the coefficient of \(Y^2\) can grow with the
new coordinates.

Write \(c=B(m)\) as in \eqref{eq:q121}, where \(m\ge3000\)
and \(m\equiv1\bmod3\). Put
\[
 \begin{aligned}
 R(T)&=mc^3T^4+(m+3)c^2T^2+c,\\
 P(T,Y)&=Y^2+2c^2T^3 Y+R(T),\\
 D(T)&=c^4T^6-R(T)=H_m(T^2).
 \end{aligned}
\]
In particular \(P=P_m\) in \eqref{eq:plane121}. We have
\(2\mid c\), \(3\Vert c\) and \(c>16(m+3)\).
Both constructions below use integer polynomials in \(m\).

\subsection{A rational surface of degree five}

Put \(G=1+T^4+(1+T^2)Y^2\) and
\[
 J=P_TG_Y-P_YG_T,\qquad
 U(T)=\operatorname{Res}_Y(P,J).
\]
The resultant uses degrees two and three in \(Y\).
It is nonzero. Indeed \(P=0\) is a smooth geometrically
integral curve by \eqref{eq:shift121}. The function \(G\)
is nonconstant on it, since on its real points \(T\) can
be arbitrarily large and \(G\ge T^4\). Its differential
therefore does not vanish identically in characteristic
zero, so \(J\) does not vanish identically on the curve.

For a polynomial \(A\) in any of our variables let \(s(A)\)
denote the sum of the squares of its coefficients after fixing
\(m\). Define
\begin{equation}\label{eq:quintic122f}
 M=2+s(P)+(1+s(U))^{12},\qquad
 Q=1+MG,\qquad F=P+XQ .
\end{equation}
Thus \(F\) has degree five in \(T,X,Y\). The coefficients of
\(U\) can be formed with a fixed degree bound in \(T\), using
zero coefficients as needed. Hence \(M\) is an integer
polynomial in \(m\).

\begin{lemma}\label{lem:quintic122f}
The surface \(F=0\) is smooth, geometrically integral and
rational over \(\mathbb Q\). All its real points have
\(|X|<1\). For every finite set of primes it has a Zariski
dense set of rational points simultaneously integral and
smooth modulo all primes of that set.
\end{lemma}
\begin{proof}
Each monomial of \(P\) is bounded in absolute value by \(G\)
on the real plane. For the mixed monomial use
\(2|T^3Y|\le T^4+T^2Y^2\). The coefficients are integers,
so their absolute values sum to at most \(s(P)\).
Hence \(|P|<Q\), which proves the real bound.

On \(Q\ne0\) we have the graph \(X=-P/Q\). The irreducible
polynomial \(P\) does not divide \(Q\) because \(G\) is
nonconstant on the curve. Primitivity of the linear equation
in \(X\) now proves geometric integrality and the graph gives
rationality. A singular point would have \(P=Q=J=0\).
Let \(a\ne0\) be the leading coefficient of \(U\).
At such a point \(U(T)=0\), so \(aT\) is an algebraic integer.
On multiplying \(P(T,Y)=0\) by \(a^6\) we obtain a monic
quadratic for \(a^3Y\) with algebraic integer coefficients.
Thus \(a^{12}G(T,Y)\) is integral. But \(Q=0\) gives
\(a^{12}G=-a^{12}/M\), a nonzero rational number of absolute
value below one. This proves smoothness.

At each prime at least one of \(Q(0,0)=1+M\) and
\(Q(0,1)=1+2M\) is a unit. Choose the corresponding pairs
of residues and use the Chinese remainder theorem. The
ordinary integer pairs lifting these residues form a Zariski
dense set in the plane. Their graph points are integral
at the prescribed primes and \(F_X=Q\) is a unit there.
\end{proof}

\subsection{A quadratic in the last coordinate}

For \(r\ge3\), write \(\mathbf X=(X_1,\ldots,X_{r-2})\).
Define
\begin{equation}\label{eq:sextic122f}
 \begin{aligned}
 k&=D(1)-1, &
 K(T)&=k\big(1+(T-1)^2\big)+(T-1),\\
 F_r(T,\mathbf X,Y)&=
 P(T,Y)+K(T)Y^2\sum_{i=1}^{r-2}X_i^2 .
 \end{aligned}
\end{equation}
The total degree is six, independently of \(r\).

\begin{lemma}\label{lem:sextic122f}
The affine hypersurface \(F_r=0\) is smooth and geometrically
integral. Every real point satisfies \(\sum X_i^2<1\).
For any given finite set of rational primes there are
infinitely many rational points simultaneously integral
and smooth modulo each of them.
\end{lemma}
\begin{proof}
The inequality \(c>16(m+3)\) gives \(k>c^4/2\).
Since \(2|T-1|\le1+(T-1)^2\), for real \(T\) we have
\[
 K(T)\ge(k-1/2)\big(1+(T-1)^2\big)
       \ge c^4 T^2/6,\qquad K(T)>0 .
\]
Together with \(R(T)\ge mc^3 T^4\) and \(R(0)>0\), this yields
\(K(T)R(T)>c^4T^6\) everywhere. The discriminant in \(Y\)
of the sextic at a real point requires
\[
         \left(1+K(T)\sum X_i^2\right) R(T)\le c^4T^6.
\]
This proves the claimed bound.

The polynomials \(K\) and \(D\) have no common root. Indeed
\(f_m(B(m)T^2)\) is irreducible of degree six as in the proof
of Lemma~\ref{lem:sieve121}. Equivalently, for a root
\(\rho\) of \(f_m\), the polynomial \(Z^2-c/\rho\) is
Eisenstein over its cubic field at any prime above three.
The field is unramified there and \(\rho\) is a unit.
At a point with \(Y=0\) the derivative in \(Y\) is
\(2c^2 T^3\ne0\), since \(R(0)\ne0\). At \(K(T)=0\), the
quadratic in \(Y\) has nonzero discriminant \(4D(T)\).
At every other singularity the derivatives in the \(X_i\)
would force all \(X_i=0\), contradicting smoothness of the
plane quartic.

Over \(\overline{\mathbb Q}(T,Y)\) the equation is
\[
              \sum X_i^2=-P/(K Y^2).
\]
The right side is nonzero and has valuation one at the
irreducible polynomial \(P\). For one \(X_i\) this proves
irreducibility. With at least two \(X_i\), homogenisation
gives a quadratic form of rank at least three. In both cases
the coefficients in \(\overline{\mathbb Q}[T,Y]\) are
coprime, proving geometric integrality.

To obtain the simultaneous local points set \(T=1\) and
all \(X_i\) except \(X_1\) equal to zero. With
\(Z=Y+c^2\) and \(W=YX_1\) we have the conic
\[
                        Z^2+kW^2=k+1 .
\]
At \((Z,W)=(1,1)\) or \((-1,1)\) the two possible values of
\(Y\) are \(1-c^2,-1-c^2\), coprime because \(c\) is even.
At each prime use a point with \(Y\) a unit and take
\(X_1=W/Y\). At an odd prime either \(2kYW\) is a unit,
giving the \(X_1\)-derivative, or \(k\) vanishes modulo the
prime and the \(Y\)-derivative is \(2Z\) modulo the prime.
At two the derivative in \(T\) is odd because \(K'(1)=1\)
and \(W=1\). These conditions persist in neighbourhoods of
the chosen local points. The smooth conic has a rational
point and hence is isomorphic to the projective line over
\(\mathbb Q\). Weak approximation, or the Chinese remainder
theorem in a rational parameter, gives infinitely many
rational points satisfying all the requirements at once.
\end{proof}

\subsection{Preserving the output sets}

\begin{theorem}\label{th:field122f}
Let \(L\) be the totally real multiquadratic extension of
Theorem~\ref{th:q121}. With the input \eqref{eq:first121},
each of the following equations gives a partition by outputs
in the indicated common ring, in the sense of
Definition~\ref{def:q121} and the paragraph after
\eqref{eq:first121}.
\[
 \begin{array}{c|c|c}
   \text{equation}&\text{domain}&\text{total degree in the unknowns}\\ \hline
   F=0&\mathcal O_L^3&5\\
   F_r=0,\ r\ge3&\mathcal O_L^r&6
 \end{array}
\]
Every input gives a smooth geometrically integral affine
hypersurface, quadratic in \(Y\), with infinitely many
rational points simultaneously integral and smooth at any
prescribed finite set of primes. In the first row the
hypersurface is rational and the indicated points are
Zariski dense. Each output has representatives with all
coordinates ordinary integers except \(Y\), which is
quadratic. For fixed ordinary integer values of the other
coordinates, there are either no integral solutions or
exactly two conjugate values of \(Y\).

The same conclusions hold over every ring
\(\mathcal O_L\subseteq R_0\subseteq\mathcal O_{EL}\) for
any totally real number field \(E\), after the computable
change of label polynomial from Theorem~\ref{th:q121}.
For the same totally real \(E\), one may also allow \(Y\) in any intermediate ring
\(\mathcal O_L\subseteq R_1\subseteq\mathcal O_{EL,S}\)
for a finite set \(S\) of places, keeping the other
coordinates in \(\mathcal O_{EL}\), or restricting them to
any subsets thereof containing \(\mathbb Z\).
The finite lists are computable given the output whenever
the domains have decidable membership.
\end{theorem}

\begin{proof}
By Lemmas~\ref{lem:quintic122f} and~\ref{lem:sextic122f}
every real conjugate of each added coordinate has absolute
value strictly below one. The norm from a number field of
definition forces that coordinate to vanish, since it is
an algebraic integer and the field is totally real.
The remaining equation is exactly \(P(T,Y)=0\). In
particular \(Y\) is now integral by monicity. Projection
and insertion of zero coordinates give inverse bijections
over the common ring. For the mixed domains take the
lists over \(\mathcal O_{EL}\) and retain the points
in the stated domains. By Theorem~\ref{th:q121} each
list retains a point with ordinary \(T\) and a quadratic
integer \(Y\) in \(L\).

For ordinary integral \(T\), the rational integer
\(D(T)\) has valuation one at three since \(3\Vert c\).
Hence there is no rational root in \(Y\). If \(Y\) is
permitted so is \(-2c^2T^3-Y\), which proves the exact
two-value assertion. The local and geometric statements
follow from the same two lemmas.
\end{proof}

Consequently even the promise of finitely many solutions
over the common ring leaves existence undecidable. Use a
program printing one value upon acceptance. The rational
points supplied at prescribed primes give no ordinary
integral point, since setting the added coordinates to zero
restores the obstruction at three.

\begin{corollary}\label{cor:binary122f}
In the sextic row, for \(r>3\), one can alternatively give
each point of the original plane quartic exactly \(2^{r-3}\)
lifts over the common ring, without changing the degree
or the local and geometric conclusions.
\end{corollary}
\begin{proof}
Write \(h=r-3\) and replace the sum of squares by
\[
 V=X_1^2+\lambda\sum_{i=2}^{r-2}X_i(X_i-1)
\]
for a positive integer \(\lambda\). At every real point
the discriminant gives \(V\le D/(KR)<1/32\). For \(T\ne0\)
use \(c^4T^6/(KR)\le6/(mc^3)\), and for \(T=0\) use
\(D(0)<0\). Each unweighted summand at an integral point
has all conjugates at least \(-1/4\). If nonzero its
normalised trace is at least \((\log4-1)/4>1/32\), by
averaging \(4x-\log|x|\ge\log4-1\) and using the norm,
as in Theorem~\ref{th:lift121f}. Thus every summand
vanishes. Exactly \(X_1=0\) and the independent choices
\(X_i\in\{0,1\}\) remain.

To make the equation smooth put
\[
 A(T,z)=4D(T)+hzK(T)R(T),\qquad
 L_0(z)=\operatorname{Res}_T(A,A_T).
\]
Here \(L_0\ne0\) since \(A(T,0)=4D(T)\) is separable of
degree six. Take \(\lambda=2+s(L_0)\), which exceeds the
Cauchy root bound for any nonconstant \(L_0\).
The cases \(K Y=0\) were already excluded from the
singular locus in Lemma~\ref{lem:sextic122f}.
Otherwise all \(X_i\)-derivatives could vanish only at
\(X_1=0\), \(X_i=1/2\) for \(i>1\).
At these values the quadratic in \(Y\) has discriminant
\(A(T,\lambda)\). A singularity would force a multiple
root of the discriminant, by differentiating the identity
\((2aY+b)^2-4a(aY^2+bY+c_0)=b^2-4ac_0\) in \(T\),
where \(a,b,c_0\) are the three coefficients. This is
impossible. Completing the squares in the \(X_i\) gives
a quadric of rank at least three after homogenisation
over \(\overline{\mathbb Q}(T,Y)\), since
\(h\lambda/4-P/(KY^2)\ne0\). Primitivity still holds.
The local points in Lemma~\ref{lem:sextic122f} have
\(X_i=0\) for \(i>1\), so the same argument applies.
\end{proof}

\subsection{A sharp bound for this type of real projection}

\begin{proposition}\label{prop:lower122f}
Suppose a real polynomial \(A(T,Y,\mathbf X)\) restricts at
\(\mathbf X=0\) to a nonzero constant multiple of \(P\),
and the projection of its real zeros onto the \(h\ge1\)
added coordinates is bounded. Then \(\deg A\ge5\) for
\(h=1\) and \(\deg A\ge6\) for \(h\ge2\). Both bounds are
attained by \eqref{eq:quintic122f} and \eqref{eq:sextic122f},
respectively.
\end{proposition}

\begin{proof}
The top form of \(P\) is \(T^3(2c^2Y+mc^3T)\), which
takes both signs. If \(\deg A\le4\), fixing any
\(\mathbf X\) leaves this quartic part up to the same
nonzero scalar. Thus \(A\) takes both signs and vanishes
somewhere on every such plane.

Suppose now \(h\ge2\) and \(\deg A\le5\).
Outside a sufficiently large ball in \(\mathbf X\), the
polynomial never vanishes and has constant sign by
connectedness, even as \(T,Y\) vary. Hence the average of
\(A(T,Y,\mathbf X)\) and \(A(T,Y,-\mathbf X)\) has that
strict sign. But its terms involving \(\mathbf X\) have
degree at most three in \(T,Y\), since the odd terms
cancel. The quartic part again takes both signs, a
contradiction.
\end{proof}

These lower bounds concern lifts of this fixed plane
equation by a bounded real projection. They give no
degree lower bound for unrestricted representations or
for the ordinary integer problem.

\section{A smooth quartic surface with simultaneous local points}
\label{sec:quartic137}

The plane quartic of Theorem~\ref{th:q121} has an obstruction
at \(3\) over the ordinary integers. We retain all its points
over every ring of totally real algebraic integers and give the
new equation rational points integral and smooth simultaneously
at any prescribed finite set of primes. In three variables this
lowers the degree in Theorem~\ref{th:field122f} from five to
four. The rational points used here lie on one plane section.
We make no density assertion on the surface.

Let \(m\ge3000\), \(m\equiv1\bmod3\), and put
\[
 \begin{aligned}
 c&=3\prod_{i=1}^8(m^2+i^2),&
 R(T)&=mc^3T^4+(m+3)c^2T^2+c,\\
 P(T,Y)&=Y^2+2c^2T^3Y+R(T).
 \end{aligned}
\]
Thus \(P\) is the polynomial in \eqref{eq:plane121}.
Introduce the rational parameters
\begin{equation}\label{eq:abc137quart}
 \begin{aligned}
 n&=4c^{10}+1,\qquad J=n^2+c,\qquad b=(J-2)/J,\\
 a&=cb(1+b)/2,\qquad t=c(1-b^2)/2,\qquad u=1-2t,\\
 k&=t^2+2at .
 \end{aligned}
\end{equation}
Use \(X\) as the new coordinate. With an integer
\(\lambda\ge J^{12}\) write
\begin{equation}\label{eq:F137quart}
 \begin{aligned}
 S&=1+T^2+Y^2,\qquad Z=X-S,\qquad A=X+a-u,\\
 B&=A^2+TA+\lambda T^2,\qquad
 F=kP+Z(B+k),\qquad \mathcal F=J^4F .
 \end{aligned}
\end{equation}
In particular
\[
   a=\frac{c(J-2)(J-1)}{J^2},\qquad
   t=\frac{2c(J-1)}{J^2}.
\]
Thus \(\mathcal F\) has coefficients in \(\Z[m,\lambda]\).

\begin{theorem}\label{th:quartic137}
For \(m\equiv5\bmod7\) take \(\lambda=7J^{12}\).
For all \(m\) in the range above there is also an effective
integer polynomial choice of \(\lambda\), agreeing with this
choice modulo \(7\) when \(m\equiv5\bmod7\). Then the following
hold.
\begin{enumerate}
\item The surface \(\mathcal F=0\) is smooth and geometrically
integral, of degree four in \(T,X,Y\), quadratic in \(Y\).
\item Over every unital subring of the ring of totally real
algebraic integers, forgetting \(X\) gives a bijection of
its points with the solutions of \(P(T,Y)=0\). The inverse
inserts \(X=1+T^2+Y^2\).
\item Given any finite set of rational primes, infinitely many
rational points of this surface are simultaneously integral
with nonvanishing gradient modulo all the specified primes.
\end{enumerate}
\end{theorem}

\subsection{The real estimate}
\begin{proof}[Proof of Theorem~\ref{th:quartic137}(ii)]
We prove that every real point belongs to one of the two regions
\begin{equation}\label{eq:regions137}
      |Z|\le 8kc^4
       \qquad\text{or}\qquad
         \frac{c}{2J}<Z+c<\frac{3c}{2J}.
\end{equation}
Both imply \(|Z(Z+c)|<1\), and neither contains \(Z=-c\).
Indeed \(J>c^{20}\), \(0<t<2c/J\), \(0<k<5c^2/J\),
\(a+t=c-c/J\), \(a>c/2\), and \(u>3/4\).
Thus at a totally real integral point the algebraic integer
\(Z(Z+c)\) has norm of absolute value below one in a number
field of definition. This forces \(Z=0\), which proves (ii)
since \(k>0\).

To check \eqref{eq:regions137}, first note that
\(|P|\le c^4 S^2\) by the displayed coefficients and
\(2|T^3Y|\le T^4+T^2Y^2\).
If \(X\ge S/2\) then \(A\ge X\) and
\(B+k\ge A^2/2\ge S^2/8\), which gives the first bound.
For the other half of the real locus put \(V=-Z=S-X\ge S/2\).
The plane section has the identity
\begin{equation}\label{eq:node137}
 F_0=F(0,X,Y)=(X-u)(A-t)^2-Y^2A^2 .
\end{equation}
For example \(k(c-2t)=2ta^2\), which gives its constant
term after translating \(X\) by \(u\). Expanding at \(T=0\)
gives
\[
 F=F_0-A^2T^2
   +T^2\big[-\lambda V+k((m+3)c^2-1+mc^3T^2+2c^2TY)\big]
   -VTA.
\]
The bracket is at most \(-\lambda V/2\), since the term
multiplied by \(k\) is bounded in absolute value by \(c^4 S\).
Completing the square in \(T\) therefore gives
\begin{equation}\label{eq:real137quart}
             0=F\le F_0-A^2T^2+VA^2/\lambda .
\end{equation}
If \(X\ge u\), then \(A\ge a>t\). The right hand side is
at most \(A^2(2t-(1-1/\lambda)V)<0\). Hence \(X<u\).
Here \(A=0\) is impossible by \eqref{eq:real137quart}.
We obtain
\[
   T^2+Y^2\le V/\lambda,\qquad
           (u-X)(A-t)^2\le VA^2/\lambda .
\]
Since \(u-X=V-T^2-Y^2-2t\ge V/2\), this gives
\(|A-t|\le2|A|/\sqrt\lambda\), hence
\(|A|\le2t\) and \(|A-t|\le4t/\sqrt\lambda\).
Also \(V\le 2(1-X)\le4c\). Consequently
\[
  Z+c=\frac{c}{J}+(A-t)-(T^2+Y^2),\qquad
  |A-t|+T^2+Y^2\le4t/\sqrt\lambda+4c/\lambda<c/(2J).
\]
This proves the second bound. The second region is necessary
for this real argument because of the isolated real node of
the section \eqref{eq:node137}.
\end{proof}

\subsection{A rational curve for simultaneous approximation}
\begin{proof}[Proof of Theorem~\ref{th:quartic137}(iii)]
The identity \eqref{eq:node137} gives rational points at \(T=0\)
by
\begin{equation}\label{eq:points137}
          X=q^2+u,\qquad Y=q\left(1-\frac{t}{q^2+a}\right).
\end{equation}
We specify a nonempty open set of parameters at each prime.

At \(p\nmid J\) with \(a-t\) a unit take \(q=0\).
The derivative in \(X\) of \(F_0\) is then \((a-t)^2\).
If \(a-t\) vanishes modulo \(p\), choose a unit \(q\)
with \(q^2+a\ne0\bmod p\). This is possible by avoiding
at most two roots when \(p>3\). At \(2,3\) we have
\(a\equiv t\equiv0\bmod p\) and use \(q=1\).
Now \(A,Y\) are units by \eqref{eq:points137}. At an odd
prime use the derivative \(-2YA^2\) in \(Y\). At two
the derivative in \(X\) reduces to \((A-t)^2\), a unit.

At \(p\mid J\) we have \(p\nmid2c\), and
\(4c(J-1)\equiv-4c\equiv (2n)^2\bmod p\) is a nonzero square.
Take \(q\in\Q_p\) with \(q^2=2t=4c(J-1)/J^2\) by
Hensel's lemma. Then \(X=1\) and
\[
 Y=q\,\frac{a+t}{a+2t},\qquad
 J(a+t)=c(J-1),\qquad
 J^2(a+2t)=c(J+2)(J-1).
\]
Thus \(Y\) and \(J^2 A\) are units, and
\(\mathcal F_Y=-2Y(J^2 A)^2\) is a unit too.
In all cases the formulae are defined on neighbourhoods of
the indicated parameters. Weak approximation in the rational
parameter gives infinitely many points satisfying all the
conditions simultaneously.

One may also choose these parameters by integer arithmetic
without factoring \(J\). Write \(q=\theta/J\) and impose
\[
 \theta\equiv 2n+Jv\pmod{J^2},\qquad nv\equiv c-1\pmod J.
\]
Then \(\theta^2\equiv4c(J-1)\bmod J^2\), so \(X\)
is integral. At each \(p\mid J\), the denominator in
\eqref{eq:points137} after replacing \(q^2\) by \(2t\)
has valuation \(-2v_p(J)\). The numerator \(q^2+a-t\)
has valuation \(-v_p(J)\). Adding the integral correction
\(q^2-2t\) to each preserves these valuations.
At the other specified primes on the branch \(q=0\) use
\(q\equiv0\bmod p^{1+v_p(a)}\) to preserve \(Y\equiv0\).
On the unit branch the chosen residue modulo \(p\) suffices.
Combine by the Chinese remainder theorem.
\end{proof}

\subsection{Smoothness and an explicit choice at the first entry}
\begin{proof}[Proof of Theorem~\ref{th:quartic137}(i)]
In \eqref{eq:node137} the two coefficients as a polynomial
in \(Y\) have no common factor in \(X\), since \(a,t\ne0\).
The rational function
\((X-u)(A-t)^2/A^2\) is not a square even over
\(\overline{\Q}(X)\). Thus this plane section is geometrically
integral. Since \(F\) is monic of degree three in \(X\),
any nontrivial factorisation would specialise to a nontrivial
one at \(T=0\). The term \(-X^2Y^2\) shows that the degree
is four.

At \(T=0\) the only possible singular point of the section
has \(Y=0,\ A=t\). There \(F_T=ZA=-t(a+t)\ne0\).
At \(T\ne0\) write
\[
 F=-B Y^2+2kc^2T^3Y+kR(T)+(X-1-T^2)(B+k).
\]
A singular point must have \(B\ne0\) and \(BY=kc^2T^3\).
On completing the square it therefore gives a singular point
of the plane equation
\[
 \Delta(T,X)=B\big[kR(T)+(X-1-T^2)(B+k)\big]+k^2c^4T^6=0 .
\]
This polynomial is monic of degree five in \(X\) and of
total degree at most six. Set \(D(T)=\operatorname{disc}_X\Delta\).
Its degree is at most \(28\). Indeed the discriminant has
ordinary degree at most eight and weighted degree twenty
when the coefficient of \(X^i\) has weight \(5-i\).
That coefficient has \(T\)-degree at most \(6-i\).

We record two elementary facts about this projection. First,
\(T^3\mid D(T)\). At \(T=0\) one has
\(\Delta=A^2(X-u)(A-t)^2\). Factor over
\(\overline{\Q}[[T]]\) into the two monic quadratics and
the monic linear factor reducing to the indicated relatively
prime powers. At \(A=0\) the value of \(\Delta\) is
\(O(T^2)\), so the quadratic lifting \(A^2\) has constant
term in the variable \(A\) divisible by \(T^2\). Its
discriminant is divisible by \(T^2\), and that of the other
quadratic by \(T\). Second, a singular point over \(T=T_0\)
forces a zero of \(D\) of order at least two. For a root
of multiplicity two the same quadratic argument applies,
because \(\Delta_T=0\) at the root. For multiplicity at
least three the Sylvester matrix of \(\Delta,\Delta_X\)
has corank at least two after specialisation, so its determinant
vanishes to order at least two.

For \(m\equiv5\bmod7\) and \(\lambda\equiv0\bmod7\),
the reductions of \(m,c,J,a,t,u,k\) are respectively
\(5,2,6,5,6,3,5\). In order of increasing degree the
coefficients of \(D(T)/T^3\) modulo \(7\) are
\[
 \begin{gathered}
 3,0,1,5,0,5,5,5,3,4,0,5,4,\\
 6,4,3,4,5,3,6,4,5,5,4,5,1 .
 \end{gathered}
\]
The discriminant of this degree \(25\) polynomial is
\(4\bmod7\). These two finite computations use only the
univariate discriminant, first in \(X\), then in \(T\).
Since the degree bound is attained in reduction, the
characteristic-zero polynomial is squarefree. Thus
\(\lambda=7J^{12}\) works directly for all inputs
\eqref{eq:first121}.

For completeness one can also choose \(\lambda\) polynomially
for the other entries, without the congruence on \(m\).
At \(Z=0\) the restriction to the smooth graph \(X=S\)
is \(kP(T,Y)\), so all its zeros are smooth by
\eqref{eq:shift121}. On \(TZ\ne0\) a singularity can occur
only at a critical value of
\[
           (T,X,Y)\longmapsto -F|_{\lambda=0}/(ZT^2).
\]
There are finitely many such values over an algebraically
closed field of characteristic zero. On each irreducible
component of the critical set the differential of the
function is zero, and therefore the function is constant
there, by separability in characteristic zero.

Here are details ensuring effectiveness and polynomial
dependence. With \(m,\lambda\) indeterminate the polynomials
\(F,F_X,F_Y,F_T,sZT-1\) have no common zero over an
algebraic closure of \(\Q(m,\lambda)\), by the preceding
critical-value argument over \(\overline{\Q(m)}\).
Compute a certificate of the unit ideal by polynomial
elimination and clear denominators, using \(J^4F\)
in place of \(F\). This produces a nonzero
\(C(m,\lambda)\in\Z[m,\lambda]\) vanishing at every bad
pair on this open set. Only finitely many integer values
of \(m\) make \(C(m,\cdot)\) identically zero. Find them
by the common roots of its coefficient polynomials.
For each such \(m\) in the required range repeat the same
calculation at fixed \(m\), obtaining a nonzero polynomial
in \(\lambda\). Let \(s(m)\) be the sum of the squares of
the coefficients in \(\lambda\) of all these certificates,
including the original one. The choice
\(\lambda=7(J^{12}+2+s(m))\) exceeds the Cauchy root bound
for the relevant nonzero certificate at each integer \(m\).
It retains the explicit reduction at seven.
\end{proof}

\begin{corollary}\label{cor:quartic137}
For the single computable totally real multiquadratic extension
\(L/\Q\) of Theorem~\ref{th:q121}, the surfaces
\eqref{eq:F137quart} with \eqref{eq:first121} give partitions
by outputs over the full ring \(\mathcal O_L\). Every input
has infinitely many rational points integral and smooth at any
prescribed finite set of primes. The existence problem on this
family is computably enumerable complete, even with a promise
of finitely many integral points in the reduction from a
one-output program. The same assertions hold over every
\(\mathcal O_L\subseteq R_0\subseteq\mathcal O_{EL}\) for a
totally real number field \(E\), with the computable change of
labels of Theorem~\ref{th:q121} and decidable membership in
\(R_0\) for the computability assertion.
\end{corollary}
\begin{proof}
The bijection in Theorem~\ref{th:quartic137}(ii) preserves
each finite set in the partition from Theorem~\ref{th:q121}.
The ring is closed under \(1+T^2+Y^2\).
One may fix a program printing exactly one value on acceptance
and none otherwise. Existence is then equivalent to acceptance,
with every fibre finite. Enumeration of integral points gives
the reverse computability bound. For ordinary integral points
the original obstruction at \(3\) persists. Completing the square
gives \(H_m(T^2)\), whose valuation at \(3\) is one for all
\(T\in\Z_3\). Thus this is a result over the indicated infinite
rings, with no assertion of undecidability over \(\Z^3\).
\end{proof}

\subsection{Quartics in all higher arities}
\label{sec:high137}

In the next construction each old integral point gives a full
affine space of choices. We retain the existence statement and
the simultaneous local points. The displayed hypersurface has
no nonzero translation symmetry over the algebraic closure.

\begin{corollary}\label{cor:high137}
For every \(r\ge4\) there is an effective integer polynomial
in the label \(m\) and \(r\) unknowns, of degree four in
the unknowns, with the following properties for the labels
of Theorem~\ref{th:quartic137}.
\begin{enumerate}
\item The affine hypersurface is smooth and geometrically
integral, quadratic in \(Y\), and has no nonzero translation
preserving it.
\item Over every unital subring \(R_0\) of the totally real
algebraic integers its points are in explicit bijection with
\[
       \{(T,Y)\in R_0^2:P(T,Y)=0\}\ \times\ R_0^{\,r-3}.
\]
\item Infinitely many rational points are simultaneously integral
and smooth modulo any prescribed finite set of primes.
\end{enumerate}
In particular the existence problem is computably enumerable
complete over the same full rings of integers as in
Corollary~\ref{cor:quartic137}, with the same label rules.
Each nonempty integral
fibre here is infinite.
\end{corollary}

\begin{proof}
Keep \(a,t,u,k,J,A\) and the polynomial choice of \(\lambda\)
from Theorem~\ref{th:quartic137}. For \(r-3\) new variables put
\[
 \begin{aligned}
 s&=\sum_{i=1}^{r-3}W_i^2,\qquad S_s=1+T^2+Y^2+s,\qquad
 Z_s=X-S_s,\\
 B_s&=A^2+TA+\lambda T^2+\mu s,\qquad
 F_s=kP+Z_s(B_s+k).
 \end{aligned}
\]
Use the equation \(J^4F_s=0\), with \(\mu\ge J^{12}\)
an integer polynomial in \(m\) chosen below, independently
of \(r\). Its coefficients are integral for the same reason
as in \eqref{eq:F137quart}.

For a real point the estimate on \(X\ge S_s/2\) is unchanged:
\(B_s+k\ge S_s^2/8\) and \(|P|\le c^4 S_s^2\).
For \(X\le S_s/2\) put \(V=-Z_s\ge S_s/2\). Using the
plane polynomial \(F_0\) of \eqref{eq:node137} gives
\[
 \begin{aligned}
 F_s={}&F_0-(T^2+s)A^2-VTA-(\mu V+k)s\\
 &+T^2\big[-\lambda V+
 k((m+3)c^2-1+mc^3T^2+2c^2TY)\big] .
 \end{aligned}
\]
The bracket is at most \(-\lambda V/2\).
Completing the square gives
\(0\le F_0-(T^2+s)A^2+VA^2/\lambda\).
For \(X\ge u\) this contradicts
\(2t-(1-1/\lambda)V<0\) as before.
For \(X<u\) it excludes \(A=0\) and yields
\[
        T^2+s+Y^2\le V/\lambda,\qquad
        (u-X)(A-t)^2\le VA^2/\lambda .
\]
Consequently the two bounds in \eqref{eq:regions137} hold
with \(Z_s\) in place of \(Z\), since the term \(T^2+Y^2\)
in the expression for \(Z+c\) is simply replaced by
\(T^2+s+Y^2\). The norm of \(Z_s(Z_s+c)\) forces
\(Z_s=0\) over \(R_0\). Hence \(P=0\), and conversely
one inserts \(X=S_s\) for any choices of the \(W_i\).
This proves (ii). Setting all \(W_i=0\) gives (iii)
from the ternary equation, preserving its three partial
derivatives.

Over the algebraic closure \(F_s\) is monic of degree three
in \(X\). A factorisation would persist on setting all
\(W_i=0\), contradicting Theorem~\ref{th:quartic137}.
At \(s=0\), including isotropic nonzero tuples,
the \(T,X,Y\) derivatives equal those of the smooth ternary
surface. At \(Z_s=0\) the restriction to that graph is
the smooth equation \(kP=0\) with free variables \(W_i\).
For the open set \(sZ_s\ne0\), temporarily regard \(s\)
as a single independent variable. The map from \(\mathbf W\)
to \(s\) has surjective differential whenever \(s\ne0\).
Thus a singular point in any arity would give one of the
four-variable equation in \(T,X,Y,s\) on this open set.
There \(\mu\) must be a critical value of
\[
             -\left.F_s\right|_{\mu=0}/(sZ_s).
\]
As in Theorem~\ref{th:quartic137}, these critical values
are finite over the algebraic closure both for the generic
label and for each fixed admissible label. Explicitly, use
polynomial elimination on \(J^4 F_s\), its four partials,
and \(v s Z_s-1\) with a new variable \(v\).
Clear denominators in a unit-ideal certificate over
\(\Q(m,\mu)\) to obtain a nonzero obstruction polynomial
in \(\Z[m,\mu]\). At the finitely many admissible labels
where its specialisation vanishes identically compute the
corresponding certificates separately. Take
\(\mu=J^{12}+2+\sum b_i(m)^2\), summing over all coefficient
polynomials in \(\mu\) in these certificates, including
the constants from exceptional labels. This exceeds the
relevant Cauchy root bounds and proves smoothness uniformly.

Finally a translation preserving the hypersurface must
preserve \(F_s\) itself by irreducibility and comparison of
leading forms. Iteration and characteristic zero imply
that the directional derivative in the translation direction
vanishes identically. For each \(i\) the coefficient of
\(W_i^3\) in that derivative is \(-4\mu\) times the
\(W_i\)-component. Thus all these components vanish.
Set \(\mathbf W=0\) and compare \(X^2T\) and \(X^2Y\)
to obtain zero \(T\)- and \(Y\)-components, respectively.
The coefficient of \(XY^2\) then gives zero \(X\)-component.
This proves (i), and (ii) gives the computability assertion
from Corollary~\ref{cor:quartic137}.
\end{proof}

\subsection{Three ordinary integers and one quadratic integer}
\label{sec:single137}

A change of coordinates removes the free variable if only
one position is allowed to use the quadratic fields in the
construction. Let \(L\) be the fixed computable totally real
multiquadratic extension of Theorem~\ref{th:q121}, and take
the first label rule \eqref{eq:first121}. Put
\[
 \mathcal D(L):=\{\alpha\in\mathcal O_L:
                         [\Q(\alpha):\Q]=2\}.
\]
In Corollary~\ref{cor:high137} take \(r=4\) and apply the
integral linear substitution \(W_1=Y+W\). Write
\(\mathcal G_m(T,X,W,Y)\) for the resulting polynomial.
The substitution has determinant one. It preserves smoothness,
geometric integrality, total degree four, the absence of
nonzero translation symmetries and simultaneous integrality
and smoothness of the rational points at any finite set of
primes. We no longer require degree two in \(Y\).

\begin{theorem}\label{th:single137}
The equations \(\mathcal G_m=0\) give partitions by outputs
on \(\Z^3\times\mathcal O_L\). The same points are obtained
on \(\Z^3\times\mathcal D(L)\). Each fixed triple of ordinary
integers admits either zero or two fourth coordinates, which
in the latter case are conjugate. The existence problem on
this family is computably enumerable complete, even for
a reduction with only finitely many solutions on every input.

More generally, the solution set is unchanged on
\(\mathcal O_{K_1}\times\mathcal O_{K_2}^2\times\mathcal O_L\)
for any totally real algebraic extensions \(K_1,K_2\) with
\(K_1\cap L=K_2\cap L=\Q\).
\end{theorem}
\begin{proof}
Work first on the largest indicated product. Apply the
real estimate and norm argument over the totally real
compositum. In the new coordinates the two resulting
identities are
\begin{equation}\label{eq:tracegraph137}
      P(T,Y)=0,\qquad X=1+T^2+Y^2+(Y+W)^2 .
\end{equation}
We cannot have \(Y\in\Z\). Indeed, at a place above three,
normalised by \(\operatorname{ord}(3)=1\), the constant
term \(Y^2+c\) in the polynomial in \(T\) has valuation
zero or one because \(3\Vert c\). Every other term has
valuation at least two by integrality of \(T\).
In particular \(Y\notin K_1\).

Since \(L/\Q\) is Galois and \(K_1\cap L=\Q\), these
fields are linearly disjoint, as one sees by using finite
Galois subextensions of \(L\). Therefore
\[
       [\Q(Y):\Q]=[K_1(Y):K_1]=2 .
\]
The second equality uses the monic quadratic \(P(T,Y)\)
in \(Y\). Its other root is the ordinary conjugate
\(Y'\) of \(Y\), so the rational trace is
\(Y+Y'=-2c^2T^3\). All conjugates of \(T\) are real
and have the same cube. Hence \(T\in\Z\).

Now \(Y\notin K_2\). Subtract the conjugate over \(K_2\)
of the graph equation from the equation itself. We get
\[
          0=2(Y-Y')(Y+Y'+W).
\]
This uniquely specifies the two remaining coordinates:
\begin{equation}\label{eq:unique137}
 W=2c^2T^3,\qquad X=1+T^2+4c^4T^6-2R(T).
\end{equation}
Indeed \(Y+W=-Y'\) and \(YY'=R(T)\). Conversely every
solution of \(P(T,Y)=0\) with \(T\in\Z,\ Y\in\mathcal O_L\)
gives a solution by these formulae. This proves the asserted
equalities of solution sets and the count for fixed \(T,X,W\).

Restrict the partition for the plane quartic in
Theorem~\ref{th:q121} to ordinary \(T\). Each output retains
the point constructed with \(T=t\in\Z\) and
\(Y=\sqrt{H_m(t^2)}-c^2t^3\). Its group is still finite
and computable given the output. Formula~\eqref{eq:unique137}
preserves its size and the disjointness of the groups.
A program which prints once on acceptance gives the
finite-solution reduction. Enumeration on the smallest
domain gives the upper computability bound for all the
domains, even without an algorithm for membership in
the \(K_i\).
\end{proof}

\begin{example}\label{ex:single137}
At \(T=1\) put \(D=c^4-mc^3-(m+3)c^2-c\).
Here \(D>0\) and \(3\Vert D\). The two roots are
\(Y=-c^2\pm\sqrt D\). They give
\[
       W=2c^2,\qquad X=2+2c^4+2D .
\]
For instance
\((-c^2+\sqrt D)^2+(c^2+\sqrt D)^2=2c^4+2D\).
This pair occurs on the specified domain exactly when
\(\sqrt D\in L\). Positivity alone does not establish
that membership.
\end{example}

There is a corresponding ternary statement. In
Theorem~\ref{th:quartic137} let \(T\in\mathcal O_{K_1}\)
and \(Y\in\mathcal O_L\), with \(X\) any totally real
algebraic integer. The same proof forces \(T\in\Z\)
and \(Y\) quadratic. Then \(X=1+T^2+Y^2\) is in the
same quadratic field and has degree two, since \(T=0\)
would give \(Y^2=-c\) and otherwise \(Y+Y'\ne0\).
Thus the ternary problem is also complete on
\(\Z\times\mathcal D(L)^2\) with a common quadratic
field. In both arities that field is allowed to vary.
Taking \(Y\) in \(\Z\) would give no solutions at all.
 
\begin{corollary}\label{cor:inert137}
Let \(F\subset L\) be unramified at three, in the sense
that every finite subfield is unramified there. For a
totally real algebraic field \(K\) with \(K\cap L=F\),
the zeros of \(\mathcal G_m\) on
\(\mathcal O_K^3\times\mathcal O_L\) are exactly the
lifts \eqref{eq:unique137} of the plane points with
\(T\in\mathcal O_F,\ Y\in\mathcal O_L\).
They give finite nonempty groups for the individual
outputs, and existence is computably enumerable complete.
One may take \(K=F\) with \(F\) infinite and \([L:F]=2\).
\end{corollary}
\begin{proof}
If \(Y\in F\), the valuation of \(Y\) at three is an
integer whenever \(Y\ne0\), and the same valuation
argument excludes it. By disjointness over \(F\),
\([F(Y):F]=2\). The trace gives \(T^3\in F\), so \(T\in F\)
by total reality. Subtraction gives the two formulae as
before. The restricted groups are finite and retain the
representatives with ordinary \(T\). Existence is equivalent
to the original output test. Computing the restricted lists
also follows if membership in \(F\) is decidable.

For the last assertion take the fixed field of inertia
at three. In any finite multiquadratic layer the wild
inertia is trivial and tame inertia is cyclic, hence has
order at most two. Inertia in the union therefore has
order at most two. It is nontrivial because a program
with an output supplies \(\sqrt{H_m(t^2)}\in L\)
with \(3\Vert H_m(t^2)\). The fixed field is unramified
at three, infinite and of index two. Since the extension
is abelian, membership in this fixed field for an element
of \(L\) is equivalent to its generated number field
being unramified at three. This is decidable.
\end{proof}

\section[Quartics with finite sets in every arity]{Adding variables to a smooth quartic without changing its integral points}
\label{sec:tower139}

In Corollary~\ref{cor:high137} the extra coordinates vary freely
over the ring of integers. We instead adjoin one coordinate at
a time. The new equation will put that coordinate at distance
less than one from an integral polynomial at every real point.
After taking a norm, the old equation is recovered exactly.
The input may be any smooth affine equation of degree at most four.

\begin{theorem}\label{th:tower139}
Fix \(n\ge1\). For each nonzero \(f\in\Z[x_1,\ldots,x_n]\)
of degree at most four with smooth affine zero locus over
\(\Q\), put
\begin{equation}\label{eq:tower139}
\begin{aligned}
 A&=1+\sum_{\alpha} f_\alpha^2,\qquad M=8A,\qquad
 S=1+\sum_{i=1}^n x_i^2,\\
 G_d(\mathbf x,w)&=f(\mathbf x)+(w-S)
                     \bigl(M(w^2+S)+d\bigr),
 \qquad f=\sum_\alpha f_\alpha\mathbf x^\alpha .
\end{aligned}
\end{equation}
There is an explicit positive integer \(d\), polynomial in
the coefficients of \(f\) with integer coefficients depending
only on \(n\), for which the following statements hold.
\begin{enumerate}
\item The affine hypersurface \(G_d=0\) is smooth and geometrically
integral of degree four. No nonzero translation over
\(\overline{\Q}\) preserves it.
\item Over every unital subring \(R\) of the totally real
algebraic integers, the map
\(\mathbf x\mapsto(\mathbf x,S(\mathbf x))\) identifies
the zeros of \(f\) in \(R^n\) bijectively with the zeros of
\(G_d\) in \(R^{n+1}\).
\item The same graph sends rational points integral and smooth
modulo every prime of a prescribed finite set to rational
points with the same properties.
\end{enumerate}
The parameter in the proof is a uniform bound. It is not
designed to minimise the size of the coefficients.
\end{theorem}

\subsection{The graph and the geometry}
\begin{proof}[Proof apart from the uniform parameter choice]
First take any integer \(d>MA\). At a real point,
\[
 |f(\mathbf x)|\le A S^2 ,
\]
since the absolute value of each monomial is at most \(S^2\)
and \(\sum |f_\alpha|\le A\). If \(w\le S/2\), the second
summand of \(G_d\) has absolute value at least \(MS^2/2\),
which is too large. At every real zero we therefore have
\begin{equation}\label{eq:distance139}
        |w-S|\le \frac{AS^2}{Mw^2}<\frac{4A}{M}=\frac12 .
\end{equation}
For a point over \(R\), take a number field containing its
coordinates. It is totally real if chosen to be generated by
them. The norm of \(w-S\) in that field is an integer of
absolute value less than one. Thus \(w=S\), and substitution
gives \(f=0\). This proves (ii). For (iii) the identity
\(G_d(\mathbf x,S(\mathbf x))=f(\mathbf x)\) gives the
claim by the chain rule, also after reduction.

Consider a factorisation over \(\mathbb C\). The polynomial
in \(w\) has degree three with constant leading coefficient
\(M\). A nontrivial factorisation would give a polynomial
root in \(\mathbb C[\mathbf x]\). There is then a real
polynomial root \(r\), since a nonreal root and its conjugate
leave a real third root by the sum of roots. By
\eqref{eq:distance139}, \(r-S\) is bounded on \(\mathbb R^n\),
so \(r=S+\delta\) for a real constant \(\delta\). Thus
\[
      f=-\delta\bigl(M((S+\delta)^2+S)+d\bigr).
\]
Since \(f\ne0\), the coefficient \(-M\delta\) of \(x_1^4\)
is a nonzero integer. Consequently
\(|f(\mathbf 0)|\ge d/M>A\), a contradiction.

Write \(S_2=\sum x_i^2\). The highest homogeneous part is
\[
 (G_d)_4=f_4-M S_2(w^2+S_2),
\]
where \(f_4=0\) is allowed. In particular the degree is four.
If a translation preserves the hypersurface, irreducibility
makes the translated polynomial a constant multiple of \(G_d\),
and the displayed part gives multiplier one. The degree-three
part of the difference is then the directional derivative of
\((G_d)_4\) along the translation vector. Its coefficient of
\(w^2\) forces all \(x_i\)-components of that vector to vanish,
and its coefficient of \(w\) forces the last component to vanish.

At \(w=S\) smoothness follows from the chain rule as in (iii).
On \(w\ne S\), a singular point would make \(d\) a critical
value of the regular function
\[
       -\frac{f}{w-S}-M(w^2+S).
\]
There are only finitely many such values over
\(\overline{\Q}\). Indeed the differential vanishes on each
irreducible component of the critical set, and a nonconstant
element of a function field in characteristic zero has
nonzero differential over the algebraically closed constant
field. It remains to choose \(d\) uniformly outside this
finite set of bad parameters.
\end{proof}

\subsection{An explicit integer polynomial for the parameter}
For an integer polynomial \(a\) write \(\|a\|_1\) for the sum
of the absolute values of its coefficients. Start with
\[
       b=n+2,\qquad D=4,\qquad H=40A(n+2)^2.
\]
Perform the following update \(n+1\) times, using the old values
on the right at each update:
\begin{equation}\label{eq:bounds139}
\begin{aligned}
 N&=(b+1)^2(D+1)^2,\\
 (b,D,H)&\longleftarrow
 \left(2^{b+1+2N},\ NbD^2,\ (NH^{bD})^N\right).
\end{aligned}
\end{equation}
One choice in Theorem~\ref{th:tower139} is
\begin{equation}\label{eq:parameter139}
                        d=2+MA+H
\end{equation}
using the final \(H\). Since \(b,D,N\) at each step depend only
on \(n\), this is an integer polynomial in the coefficients
of \(f\).

\begin{proof}[Proof of the bound]
Over \(\overline{\Q}\) the bad parameters are defined by the
existence of \((\mathbf x,w)\) satisfying \(G_d=0\) and the
vanishing of its \(n+1\) partial derivatives in these coordinates.
The initial \(b,D,H\) bound the number, total degree and
coefficient norm of these polynomials, counting \(d\) as a
variable. Indeed \(\|G_d\|_1\le A+(n+2)(M(n+2)+1)\),
and differentiation costs at most a factor of four.

We show that eliminating one existential variable from a
Boolean combination of zero tests on at most \(b\) polynomials
with these bounds gives a Boolean combination with the
updated bounds. Denote the variable by \(z\). Split into
at most \(2^b\) assignments of zero or nonzero to the
polynomials and keep those assignments satisfying the
Boolean formula. For one such assignment let \(h_1,\ldots,h_e\)
be the polynomials required to vanish and \(g\) the product
of those required to be nonzero, with empty product one.
For fixed values of the remaining variables the test becomes
\[
    \exists z\quad h_1(z)=\cdots=h_e(z)=0,\quad g(z)\ne0
       \quad\Longleftrightarrow\quad
          g^D\notin (h_1,\ldots,h_e)
                  \ \text{in }\overline{\Q}[z].
\]
For a nonzero ideal this follows by taking a greatest common
divisor, whose roots have multiplicity at most \(D\).
For the zero ideal it is just the test that \(g\) is not the
zero polynomial.

Membership is equivalent to \(g^D\) belonging to the linear
span of
\[
      z^j h_i,\qquad 0\le j\le bD+bD^2,\qquad 1\le i\le e .
\]
Indeed the successive two-polynomial B\'ezout identities
express the greatest common divisor with coefficient degrees
at most \(bD\), since each step adds at most \(D\).
Multiplication by the quotient of \(g^D\) by that divisor
adds at most \(bD^2\). This argument skips zero generators,
and the zero ideal is tested by the same span.

Form the coefficient matrix in \(z\) of the displayed
polynomials and compare its rank with the rank after adjoining
the column of \(g^D\). There are at most \(1+D+bD+bD^2\)
rows and \(1+b(1+bD+bD^2)\) columns, each at most \(N\).
Before specialisation each entry has degree at most \(bD^2\)
and norm at most \(H^{bD}\) in the remaining variables.
The two matrices together have at most \(2\cdot4^N\) minors.
Each has degree at most \(NbD^2\) and norm at most
\(N!H^{bDN}\le(NH^{bD})^N\). This proves
\eqref{eq:bounds139} and includes all degree drops under
specialisation.

After eliminating all \(n+1\) coordinates the tests concern
univariate integer polynomials in \(d\). Every root of a
nonzero one has absolute value at most \(1+H\), by the
elementary polynomial root bound. Outside this disk all the
tests have fixed truth values, including those on identically
zero polynomials. The bad set is finite by the preceding
critical-value argument, so it contains no point outside
the disk. Equation~\eqref{eq:parameter139} proves the claim.
\end{proof}

For a smaller choice on a one-parameter input one can instead
use the certificate procedure in the proof of
Theorem~\ref{th:quartic137}. On the open set \(w\ne S\)
adjoin \(v(w-S)-1\) to the singularity equations. Over the
field of rational functions in the label and \(d\), their
ideal is the unit ideal by the same critical-value argument.
Clearing a certificate gives a nonzero integer polynomial
in the label and \(d\). Repeat at each of the finitely many
integer labels for which this polynomial vanishes identically
in \(d\). Add to \(2+MA\) the sums of the squares of the
coefficients in \(d\) of the original and all the repeated
certificates after clearing denominators. At each label at
least one resulting polynomial in \(d\) is nonzero, and its
root bound is smaller than this choice.

\begin{corollary}\label{cor:tower139}
For each fixed \(r\ge3\) there is an integer polynomial in
\(m\) and \(r\) unknowns, of degree four in the unknowns,
giving a smooth geometrically integral affine hypersurface
without nonzero translation symmetry. Its integral points
over every unital subring of the totally real algebraic
integers are in explicit bijection with those of
\eqref{eq:plane121}, for the labels of
Theorem~\ref{th:quartic137}. Infinitely many rational points
are simultaneously integral and smooth modulo any prescribed
finite set of primes.

In particular over the full ring \(\mathcal O_L\) of
Theorem~\ref{th:q121}, the single polynomial input rule
\eqref{eq:first121} gives a partition by outputs in every
such arity. The same holds with the label rules of that
theorem over all rings
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL}\) for
totally real number fields \(E\).
\end{corollary}
\begin{proof}
Start with the integer polynomial \(\mathcal F\) of
Theorem~\ref{th:quartic137} in three variables. Its degree-four
part contains \(-J^4 X^2 Y^2\) and \(-J^4 X^2 T^2\).
For a possible translation direction, the coefficient of
\(X^2\) in the directional derivative of that part first
forces the \(T,Y\) components to vanish, and the coefficient
of \(X\) then forces the \(X\) component to vanish.
Apply Theorem~\ref{th:tower139} successively \(r-3\) times.
The inverse on the integral points appends one sum of
squares plus one at each step. This preserves the entire
finite set attached to each output, and the same graph
lifts the simultaneous rational points. Every coefficient
is polynomial in \(m\) because the arity is fixed.
\end{proof}

The first two steps from two to four coordinates can also
be made without the simultaneous local condition by applying
Theorem~\ref{th:tower139} twice to \eqref{eq:plane121}.
The case \(r=4\) with that condition uses just one application
to \eqref{eq:F137quart}.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}